\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PPP}{\operatorname{PPP}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Cyc}{\operatorname{Cyc}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cS}{\mathcal S}

\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Mesoscopic cycles of comparable-rate Luce permutations}
\author{Christopher D. Long}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $X_{n,i}$ be independent exponential clocks with rates
$1\leq \theta_{n,i}\leq \kappa$, and let $\sigma_n(i)$ be the rank of
$X_{n,i}$ among the $n$ clocks.  We prove that
\[
  \E C_{n,r_n}\sim \frac1{r_n}
  \qquad (r_n\to\infty,\ r_n=o(n)),
\]
and that, for every $a_n\to\infty$ with $a_n=o(n)$, the point process of
cycle lengths divided by $a_n$ converges vaguely on $(0,\infty)$ to the
Poisson point process with intensity $\dd x/x$.  The proof uses no
quenched local law, no uniform regularity of the terminal clock tail, no
residual joint-cycle theorem, and no macroscopic cycle-limit input.  Its
main ingredients are a marked involutive clock-swap identity, uniform
integrability of the swap factors, and a finite-endpoint mixing theorem
in mean conditional total variation relative to a coarse clock
environment.  The endpoint theorem is formulated with a free admissible
terminal-window depth.  The square-root choice suffices for qualitative
mesoscopic convergence, while a logarithmic-depth specialization gives
polynomial endpoint-mixing error on the logarithmic windows used in
quantitative order problems.  A tilted version of the one-cycle identity
gives the limiting Laplace functional.
\end{abstract}

\tableofcontents

\section{Model, prior input, and main result}

For each $n$, let
\[
  X_{n,i}\sim \Exp(\theta_{n,i}),\qquad 1\leq i\leq n,
\]
be independent, where throughout
\begin{equation}\label{eq:comparable}
  1\leq \theta_{n,i}\leq \kappa
\end{equation}
for one fixed $\kappa<\infty$.  Since the clocks are continuous, they are
almost surely distinct.  The associated Luce permutation is
\[
  \sigma_n(i)=1+\#\{j:X_{n,j}<X_{n,i}\}.
\]
Thus both the domain and the range of $\sigma_n$ are identified with
$[n]:=\{1,\dots,n\}$.  This is the exponential-race representation of
the Luce ranking model; see Luce~\cite{Luce1959}.

Chatterjee, Diaconis, and Kim ask about the cycle structure of Luce
permutations in their introduction~\cite{CDK2024}; Borga, Chatterjee,
and Diaconis raise joint cycle-count questions in
Section~5.2 of~\cite{BCD2026}. The results here answer the mesoscopic
part of these questions for uniformly comparable rate arrays. They do
not address arbitrary positive arrays or fixed-length cycles. The name
``Conjecture 13.1'' in an earlier draft referred to the author's archived
research manuscript, not to a numbered conjecture of those authors.

For a permutation $\sigma$, let $C_r(\sigma)$ denote its number of
$r$-cycles, let $L_\sigma(v)$ be the length of the cycle containing $v$,
and write
\[
  L_n(v):=L_{\sigma_n}(v),\qquad C_{n,r}:=C_r(\sigma_n).
\]
Let $I_n$ be uniform on $[n]$, independent of the clocks.  For two
probability measures on a finite or countable space we use the convention
\[
  \|\mu-\nu\|_{\TV}:=\sup_A|\mu(A)-\nu(A)|
  =\frac12\sum_x|\mu(x)-\nu(x)|.
\]
We write $C_c^+((0,\infty))$ for the nonnegative continuous functions
with compact support in $(0,\infty)$.

The endpoint construction needs only a localized bound on the probability
that a uniform root lies in a short cycle.  This bound is proved
internally below from the exact master switch and selected-factor moment
bounds.  Corollary~\ref{cor:root-crude} gives
\[
  \Pp\bigl(L_n(I_n)\leq a\bigr)\leq C_\kappa a/n
  \qquad(a\leq n/2).
\]
Consequently no macroscopic $\mathrm{PD}(1)$ or $\mathrm{GEM}(1)$ input
is used in this paper.

\begin{theorem}[Mesoscopic cycle laws]\label{thm:main}
Assume~\eqref{eq:comparable}.

\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For every pair of integer sequences $r_-(n),r_+(n)$ satisfying
\[
  r_-(n)\longrightarrow\infty,
  \qquad r_+(n)=o(n),
  \qquad r_-(n)\leq r_+(n),
\]
one has
\begin{equation}\label{eq:uniform-first-moment}
  \sup_{r_-(n)\leq r\leq r_+(n)}
  \left|r\E C_{n,r}-1\right|\longrightarrow0.
\end{equation}
In particular, $\E C_{n,r_n}\sim 1/r_n$ whenever
$r_n\to\infty$ and $r_n=o(n)$.

\item If $a_n\to\infty$ and $a_n=o(n)$, then
\begin{equation}\label{eq:point-process-def}
  \Xi_n:=\sum_{C\in\Cyc(\sigma_n)}\delta_{|C|/a_n}
\end{equation}
converges vaguely in distribution on $(0,\infty)$ to
\[
  \PPP\!\left(\frac{\dd x}{x}\right).
\]
Equivalently, cycle counts in finitely many pairwise disjoint compact
intervals converge jointly to independent Poisson random variables with
means given by the $\dd x/x$-masses of those intervals.
\end{enumerate}
\end{theorem}

\begin{remark}
The endpoint theorem proved below is stronger than the scalar identity
needed for the main result: it treats every fixed number of roots and
controls the endpoint vector in mean conditional total variation.  Only
the one- and two-root cases are used to prove $L^2$ concentration of the
scalar switching intensity.  Part~(ii) is then obtained from the same
one-cycle identity under a bounded downward exponential tilt.
\end{remark}

\section{An elementary orbit-intersection bound}

\begin{lemma}[Intersection of two orbit segments]
\label{lem:segment-intersection}
Let $\sigma$ be any permutation of $[n]$, and let $I,J$ be independent
uniform elements of $[n]$.  For integers $r,s\geq0$,
\begin{equation}\label{eq:segment-intersection}
 \Pp\left(
 \{\sigma^t(I):0\leq t\leq r\}
 \cap
 \{\sigma^u(J):0\leq u\leq s\}\neq\varnothing
 \ \middle|\ \sigma,I
 \right)
 \leq \frac{r+s+1}{n}.
\end{equation}
\end{lemma}

\begin{proof}
Put $A=\{\sigma^t(I):0\leq t\leq r\}$.  The set of starting points $x$
whose first $s$ iterates intersect $A$ is
\[
  \bigcup_{u=0}^s\sigma^{-u}(A).
\]
All these points lie on the cycle of $I$.  Along that cycle, $A$ is a
contiguous arc, possibly with repetitions if the cycle is short, and the
union of its first $s$ backward shifts has at most $r+s+1$ distinct
points.  Since $J$ is uniform,~\eqref{eq:segment-intersection} follows.
\end{proof}

\section{An exact clock-swap identity}

For the remainder of the paper we suppress the subscript $n$ when no
confusion is possible.  For all labels $i,j$, define
\begin{equation}\label{eq:Rij-def}
  R_{ij}(X)
  :=\exp\!\left\{-(\theta_i-\theta_j)(X_j-X_i)\right\},
\end{equation}
so in particular $R_{ii}=1$.  For distinct labels $i,j$, let $T_{ij}$ be
the involution that exchanges $X_i$ and $X_j$ and leaves all other clocks
unchanged.

\begin{lemma}[Change of measure under a clock swap]
\label{lem:swap-rn}
For distinct $i,j$,
\begin{equation}\label{eq:perm-after-swap}
  \sigma_{T_{ij}X}=\sigma_X\circ(i\,j),
\end{equation}
and
\begin{equation}\label{eq:rn-swap}
  \frac{\dd(\Pp\circ T_{ij})}{\dd\Pp}(X)=R_{ij}(X).
\end{equation}
Consequently, for every nonnegative measurable $G$,
\begin{equation}\label{eq:swap-cov}
  \E\bigl[R_{ij}(X)G(T_{ij}X)\bigr]=\E G(X).
\end{equation}
\end{lemma}

\begin{proof}
Swapping $X_i$ and $X_j$ exchanges the ranks assigned to the labels $i$
and $j$, proving~\eqref{eq:perm-after-swap}.  The joint density of $X$ is
\[
  f(x)=\prod_{k=1}^n\theta_k e^{-\theta_kx_k}\1_{\{x_k>0\}}.
\]
Thus
\[
  \frac{f(T_{ij}x)}{f(x)}
  =\exp\{(\theta_i-\theta_j)(x_i-x_j)\}
  =R_{ij}(x),
\]
which proves~\eqref{eq:rn-swap};~\eqref{eq:swap-cov} is the associated
change-of-variables identity.
\end{proof}

The following marked identity is the central exact relation.  For a
permutation $\sigma$ and a label $j$, write $\mathcal C_\sigma(j)$ for
the vertex set of the cycle containing $j$.

\begin{proposition}[Marked master switching identity]
\label{prop:master-switch}
Let $1\leq r<n$, and let
$\Psi:[n]^2\times S_n\to[0,\infty)$ be arbitrary.  Then
\begin{align}
 &\E\sum_{\substack{i\in[n]\\L_\sigma(i)>r}}
 R_{i,\sigma^r(i)}(X)
 \Psi\bigl(i,\sigma^r(i),\sigma\circ(i\,\sigma^r(i))\bigr)
 \nonumber\\
 &\qquad=
 \E\sum_{\substack{j\in[n]\\L_\sigma(j)=r}}
 \ \sum_{i\notin\mathcal C_\sigma(j)}
 \Psi(i,j,\sigma).
 \label{eq:marked-master-switch}
\end{align}
In particular, for every $\Phi:S_n\to[0,\infty)$,
\begin{equation}\label{eq:master-switch}
 r(n-r)\E\bigl[C_r(\sigma)\Phi(\sigma)\bigr]
 =
 \E\sum_{\substack{i\in[n]\\L_\sigma(i)>r}}
 R_{i,\sigma^r(i)}(X)
 \Phi\bigl(\sigma\circ(i\,\sigma^r(i))\bigr).
\end{equation}
Both identities extend by linearity whenever the displayed terms are
integrable.
\end{proposition}

\begin{proof}
For distinct $i,j$, let
\[
  A_{ij}^{(r)}=\{j=\sigma^r(i),\ L_\sigma(i)>r\}.
\]
On $A_{ij}^{(r)}$, the labels $i,j$ lie on the same cycle, at directed
distance $r$.  Right-composition by $(i\,j)$ swaps the outgoing edges of
$i$ and $j$ and splits that cycle into cycles of lengths $r$ and
$L_\sigma(i)-r$; the $r$-cycle contains $j$.

By Lemma~\ref{lem:swap-rn},
\begin{align*}
 &\E\left[
   \1_{A_{ij}^{(r)}}R_{ij}(X)
   \Psi\bigl(i,j,\sigma\circ(i\,j)\bigr)
 \right] \\
 &\qquad=
 \E\left[
   \1_{A_{ij}^{(r)}}(T_{ij}X)\Psi(i,j,\sigma_X)
 \right].
\end{align*}
In terms of $\sigma_X$, the event $A_{ij}^{(r)}(T_{ij}X)$ says exactly
that $j$ belongs to an $r$-cycle and that $i$ lies outside
$\mathcal C_{\sigma_X}(j)$: right-composition by $(i\,j)$ then merges the
two cycles, and $j$ is at directed distance $r$ from $i$ in the merged
cycle.  Summing over ordered pairs $i\ne j$ proves
\eqref{eq:marked-master-switch}.

For $\Psi(i,j,\sigma)=\Phi(\sigma)$, every $r$-cycle contributes $r$
choices for $j$, and for each such $j$ there are $n-r$ choices for $i$
outside that cycle.  This gives~\eqref{eq:master-switch}.
\end{proof}

Define the switching intensity
\begin{equation}\label{eq:S-def}
  S_{n,r}
  :=\sum_{i:L_n(i)>r}R_{i,\sigma_n^r(i)}(X).
\end{equation}
Taking $\Phi\equiv1$ in Proposition~\ref{prop:master-switch} gives the
exact identity
\begin{equation}\label{eq:first-switch-exact}
  r(n-r)\E C_{n,r}=\E S_{n,r}.
\end{equation}
Thus Theorem~\ref{thm:main}(i) will follow once we prove
$S_{n,r}/n\to1$ in $L^1$, uniformly over mesoscopic windows.

\section{Uniform integrability of the swap factors}

The factors $R_{ij}$ are unbounded.  Comparability of the rates gives
precisely the uniform integrability needed below.

Set
\begin{equation}\label{eq:lambda-kappa}
 \lambda_\kappa:=
 \begin{cases}
   \infty,&\kappa=1,\\[1mm]
   \dfrac{\kappa}{\kappa-1},&\kappa>1.
 \end{cases}
\end{equation}

\begin{lemma}[Selected-pair tail bound]
\label{lem:selected-tail}
Suppose $\kappa>1$.  For every $n,r$ and $u\geq0$,
\begin{equation}\label{eq:selected-log-tail}
 \frac1n\E\sum_{i:L_n(i)>r}
 \1_{\{\log R_{i,\sigma_n^r(i)}>u\}}
 \leq 2e^{-\lambda_\kappa u}.
\end{equation}
Consequently, for every $A\geq1$,
\begin{equation}\label{eq:selected-R-tail}
 \frac1n\E\sum_{i:L_n(i)>r}
 R_{i,\sigma_n^r(i)}
 \1_{\{R_{i,\sigma_n^r(i)}>A\}}
 \leq C_\kappa A^{-1/(\kappa-1)}.
\end{equation}
If $\kappa=1$, then $R_{ij}\equiv1$.
\end{lemma}

\begin{proof}
Write $j=\sigma_n^r(i)$.  If $\theta_i>\theta_j$ and
$\log R_{ij}>u$, then
\[
  (\theta_i-\theta_j)(X_i-X_j)>u,
\]
so
\[
  X_i>\frac{u}{\theta_i-\theta_j}
      \geq \frac{u}{\theta_i-1}.
\]
For $\theta_i>1$,
\[
 \Pp\left(X_i>\frac{u}{\theta_i-1}\right)
 =\exp\left\{-\frac{\theta_i}{\theta_i-1}u\right\}
 \leq e^{-\lambda_\kappa u},
\]
because $a/(a-1)$ is decreasing on $(1,\kappa]$.  Summing over $i$
gives at most $ne^{-\lambda_\kappa u}$.

If $\theta_j>\theta_i$ and $\log R_{ij}>u$, the same argument gives
$X_j>u/(\theta_j-1)$.  The set
$\{i:L_n(i)>r\}$ is invariant under $\sigma_n^r$, and the map
$i\mapsto\sigma_n^r(i)$ is a bijection of this set.  Reindexing by $j$
therefore gives another contribution at most
$ne^{-\lambda_\kappa u}$.  This proves~\eqref{eq:selected-log-tail}.

For a nonnegative random variable $Z$,
\[
  \E[Z\1_{\{Z>A\}}]
  =A\Pp(Z>A)+\int_A^\infty\Pp(Z>t)\dd t.
\]
Apply this layer-cake identity to the averaged counting measure in
\eqref{eq:selected-log-tail}, using $u=\log t$.  Since
$t^{-\lambda_\kappa}$ is integrable at infinity,
\[
 A^{1-\lambda_\kappa}
 +\int_A^\infty t^{-\lambda_\kappa}\dd t
 \leq C_\kappa A^{1-\lambda_\kappa}
 =C_\kappa A^{-1/(\kappa-1)}.
\]
This proves~\eqref{eq:selected-R-tail}.
\end{proof}

\begin{corollary}[Moments of selected swap factors]
\label{cor:selected-moments}
For every $1\leq p<\lambda_\kappa$,
\begin{equation}\label{eq:selected-p-moment}
 \sup_{n\geq1}\sup_{1\leq r<n}
 \frac1n\E\sum_{i:L_n(i)>r}R_{i,\sigma_n^r(i)}^p
 <\infty.
\end{equation}
Moreover,
\begin{equation}\label{eq:independent-p-moment}
 \sup_{n\geq1}\max_{i,j\in[n]}\E R_{ij}^p<\infty.
\end{equation}
\end{corollary}

\begin{proof}
When $\kappa=1$, every swap factor equals one.  Suppose $\kappa>1$.
For $t\geq1$,~\eqref{eq:selected-log-tail} with $u=\log t$ gives
\[
 \frac1n\E\sum_{i:L_n(i)>r}
 \1_{\{R_{i,\sigma_n^r(i)}>t\}}
 \leq 2t^{-\lambda_\kappa}.
\]
Layer-cake integration for the $p$th moment is finite uniformly in
$n,r$ because $p<\lambda_\kappa$.  Repeating the same two-case
argument for a fixed ordered pair gives
$\Pp(\log R_{ij}>u)\leq2e^{-\lambda_\kappa u}$ uniformly in $i,j$.
A second layer-cake integration proves~\eqref{eq:independent-p-moment}.
\end{proof}

\begin{corollary}[Crude cycle and root bounds]
\label{cor:root-crude}
Uniformly in $1\le r<n$,
\begin{equation}\label{eq:cycle-crude}
 \E C_{n,r}\leq \frac{C_\kappa n}{r(n-r)}.
\end{equation}
If $I_n$ is uniform on $[n]$, independently of the clocks, then for
$a\le n/2$,
\begin{equation}\label{eq:root-crude}
 \Pp\bigl(L_n(I_n)\le a\bigr)\leq C_\kappa a/n.
\end{equation}
In particular, submacroscopic root-cycle escape follows directly from
uniform rate comparability.
\end{corollary}

\begin{proof}
Take $p=1$ in Corollary~\ref{cor:selected-moments}.  Then
$\E S_{n,r}\le C_\kappa n$, and the exact identity
\eqref{eq:first-switch-exact} gives~\eqref{eq:cycle-crude}.  Since
\[
 \Pp\bigl(L_n(I_n)=r\bigr)=\frac{r\E C_{n,r}}n,
\]
we obtain, for $a\le n/2$,
\[
 \Pp\bigl(L_n(I_n)\le a\bigr)
 \le C_\kappa\sum_{r\le a}\frac1{n-r}
 \le C_\kappa' a/n.
\]
\end{proof}

For $A\geq1$, define
\begin{equation}\label{eq:F-A-def}
 F_A(i,j):=R_{ij}\wedge A.
\end{equation}

\begin{lemma}[Independent-pair normalization]
\label{lem:independent-pair}
For each fixed ordered pair $i,j$,
\begin{equation}\label{eq:ERij-one}
  \E R_{ij}=1.
\end{equation}
If $\kappa>1$, then uniformly in $i,j$ and $A\geq1$,
\begin{equation}\label{eq:independent-R-tail}
 \E\left[R_{ij}\1_{\{R_{ij}>A\}}\right]
 \leq C_\kappa A^{-1/(\kappa-1)}.
\end{equation}
If $I,J$ are independent uniform labels, independent of the clocks, then
\begin{equation}\label{eq:muA-def}
  \mu_{n,A}:=\E F_A(I,J)
\end{equation}
satisfies
\begin{equation}\label{eq:muA-one}
  0\leq 1-\mu_{n,A}
  \leq C_\kappa A^{-1/(\kappa-1)}
\end{equation}
when $\kappa>1$, uniformly in $n$; for $\kappa=1$ one has
$\mu_{n,A}=1$ for $A\geq1$.
\end{lemma}

\begin{proof}
If $i=j$, then $R_{ii}=1$.  If $i\ne j$, independence gives
\begin{align*}
 \E R_{ij}
 &=\E e^{(\theta_i-\theta_j)X_i}
   \E e^{-(\theta_i-\theta_j)X_j}\\
 &=\frac{\theta_i}{\theta_j}\frac{\theta_j}{\theta_i}=1.
\end{align*}
The moment-generating factors are finite because the positive exponent
is always strictly smaller than the corresponding exponential rate.
For a fixed pair, the same two-case argument as in
Lemma~\ref{lem:selected-tail} gives
$\Pp(\log R_{ij}>u)\leq2e^{-\lambda_\kappa u}$, uniformly in
$i,j$.  Layer-cake integration therefore proves
\eqref{eq:independent-R-tail}.  Since
\[
  1-\E(R_{IJ}\wedge A)
  =\E[(R_{IJ}-A)_+]
  \leq \E[R_{IJ}\1_{\{R_{IJ}>A\}}],
\]
averaging over $I,J$ proves~\eqref{eq:muA-one}.
\end{proof}

\section{Conditional matching structure inside clock blocks}
\label{sec:block-structure}

We next record, with proof, the only structural fact about the Luce
permutation used in the endpoint argument.

Let
\[
  0=t_0<t_1<\cdots<t_d=T
\]
be a deterministic partition, and let $B_a=(t_{a-1},t_a]$.  Put
\[
 H_a=\{i:X_i\in B_a\},\qquad m_a=|H_a|,
\]
and let $H_*=\{i:X_i>T\}$.  The ranks occupied by clocks in $B_a$ form
the consecutive interval
\[
 Q_a=\left\{1+\sum_{c<a}m_c,\dots,\sum_{c\leq a}m_c\right\},
\]
while $Q_*$ is the terminal rank interval of size $|H_*|$.

Let $\cH$ be generated by the sets $H_a,H_*$ and, for every block, the
ordered but unlabeled clock values in that block.  Thus $\cH$ does not
reveal which label in $H_a$ receives which rank in $Q_a$.

\begin{lemma}[Conditional permanental rows]
\label{lem:permanental-rows}
Conditional on $\cH$, the restrictions
\[
  \sigma:H_a\longrightarrow Q_a
\]
are independent over the blocks.  If the ordered clock values in block
$a$ are $s_{a,1}<\cdots<s_{a,m_a}$, then for a bijection
$\pi:H_a\to Q_a$,
\begin{equation}\label{eq:row-law}
 \Pp(\sigma|_{H_a}=\pi\mid\cH)
 =\frac{1}{Z_a}
 \prod_{i\in H_a}e^{-\theta_i s_{a,\pi(i)-\min Q_a+1}},
\end{equation}
where $Z_a$ is the corresponding permanent.  After any compatible
collection of source-target pairs has been exposed, the same statement
holds on each residual submatrix, independently across rows.
\end{lemma}

\begin{proof}
The joint density of the clocks in block $a$, before labels are assigned
to the ordered values, is
\[
  \prod_{i\in H_a}\theta_i e^{-\theta_i x_i}.
\]
For a fixed assignment of the ordered values to the labels, the factor
$\prod_{i\in H_a}\theta_i$ is independent of the assignment, leaving the
weight in~\eqref{eq:row-law}.  Since the original clock density factors
over labels and the blocks are disjoint, the assignments in different
blocks are conditionally independent.  Conditioning further on a set of
compatible assignments simply fixes the corresponding factors and
leaves the same weighted-bijection law on the residual source and target
sets.
\end{proof}

\begin{lemma}[Hereditary flatness]
\label{lem:flatness}
Suppose $B_a$ has width at most $h$.  Conditional on $\cH$ and on any
compatible previous exposures, let a residual row have $m\geq1$ targets.
For every residual source $x$ and residual target $y$,
\begin{equation}\label{eq:flat-marginal}
  \frac{e^{-\beta}}m
  \leq
  \Pp(\sigma(x)=y\mid\cH,\text{exposures})
  \leq
  \frac{e^{\beta}}m,
  \qquad \beta:=\kappa h.
\end{equation}
Consequently, the one-edge law is at total-variation distance at most
$\frac12(e^\beta-1)$ from the uniform law on the residual targets.  The same
bound holds after pushing the targets forward through any partition into
categories.
\end{lemma}

\begin{proof}
Fix two residual targets $y,z$.  In every residual matching with
$x\mapsto y$, let $u$ be the source assigned to $z$, and interchange the
targets assigned to $x$ and $u$.  This is a bijection onto the residual
matchings with $x\mapsto z$.  If the corresponding clock values are
$s_y,s_z\in B_a$, the ratio of the two matching weights is
\[
 \exp\{(\theta_x-\theta_u)(s_y-s_z)\},
\]
which lies in $[e^{-\kappa h},e^{\kappa h}]$.  Summing over matchings
shows that the marginal weights for any two targets have ratio in the
same interval.  If $p_y$ are $m$ positive numbers summing to one and
$p_y/p_z\in[e^{-\beta},e^\beta]$ for all $y,z$, then
$e^{-\beta}/m\leq p_y\leq e^\beta/m$, proving
\eqref{eq:flat-marginal}.  The total-variation assertion follows from
\[
  \frac12\sum_y\left|p_y-\frac1m\right|
  \leq \frac12(e^\beta-1),
\]
and total variation cannot increase under a measurable map.
\end{proof}

\section{A core-tail environment at the scale of an endpoint window}
\label{sec:environment}

Fix an integer $q\geq1$ and integer sequences $r_-(n),r_+(n)$ with
\[
 r_-\longrightarrow\infty,
 \qquad r_+=o(n),
 \qquad r_-\leq r_+.
\]
The endpoint argument uses the cycle-length information only through
\begin{equation}\label{eq:local-root-escape}
 \zeta_n:=\Pp\bigl(L_n(I_n)\leq r_+\bigr).
\end{equation}
By Corollary~\ref{cor:root-crude}, for all sufficiently large $n$,
\begin{equation}\label{eq:zeta-quantitative}
 \zeta_n\leq C_\kappa r_+/n.
\end{equation}
Set
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 K&:=q r_+,
 &\delta&:=\frac Kn,
 &L_\delta&:=\log\frac1\delta,\\
 h&:=\delta^{1/4},
 &T&:=\frac{1}{4\kappa}L_\delta,
 &\rho&:=e^{-T}=\delta^{1/(4\kappa)},\\
 M&:=n\delta^{1/2}=\sqrt{nK}.
 \end{aligned}
\end{equation}
All these quantities may depend on $n$; $q$ is fixed.  We work only for
sufficiently large $n$, so $0<\delta<1/2$.

Partition $[0,T]$ into $d=\lceil T/h\rceil$ equal intervals.  Their
common width $\ell=T/d$ satisfies $h/2\leq\ell\leq h$ for all large
$n$.  Fix a constant $\tau_0\in(0,1)$, and call a finite block \emph{early}
if its right endpoint is at most $\tau_0$.  Let $\mathsf E$ be the set of
early block indices, and put $d_{\mathrm E}=|\mathsf E|$.  Then
\begin{equation}\label{eq:d-e-bounds}
 d\leq C h^{-1}L_\delta,
 \qquad
 c h^{-1}\leq d_{\mathrm E}\leq C h^{-1}.
\end{equation}

For blocks $a,b\in\{1,\dots,d,*\}$, define
\begin{equation}\label{eq:Nab-initial}
  N_{ab}:=|Q_a\cap H_b|.
\end{equation}

We use the following elementary Bernoulli bounds.  If $Z_j$ are
independent Bernoulli variables and $\mu=\sum_j\E Z_j$, then
\begin{equation}\label{eq:chernoff-lower}
  \Pp\left(\sum_jZ_j\leq\frac\mu2\right)\leq e^{-\mu/8},
\end{equation}
and, for $x\geq0$,
\begin{equation}\label{eq:chernoff-upper}
  \Pp\left(\sum_jZ_j\geq \mathrm e\mu+x\right)\leq e^{-x}.
\end{equation}
The first is the usual multiplicative Chernoff bound.  For the second,
$\E e^{\sum Z_j}\leq\exp((\mathrm e-1)\mu)$ and Markov's inequality give
\[
 \Pp\left(\sum Z_j\geq \mathrm e\mu+x\right)
 \leq e^{(\mathrm e-1)\mu-\mathrm e\mu-x}\leq e^{-x}.
\]

\begin{lemma}[Uniform core-tail environment]
\label{lem:good-environment}
There are constants $c,C>0$, depending only on $\kappa$ and $\tau_0$, and
events $\cG_n$ such that
\begin{equation}\label{eq:environment-failure}
 \Pp(\cG_n^c)
 \le C\left[
 h^{-1}L_\delta e^{-cM}
 +n^2h^{-1}e^{-chM}
 +n^{-2}
 \right].
\end{equation}
In particular, $\Pp(\cG_n)\to1$.  On $\cG_n$:

\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Every finite block satisfies
\begin{equation}\label{eq:finite-row-lower}
  m_a\geq cM.
\end{equation}

\item For every integer interval $J\subset[n]$ with $|J|\geq cM$ and
every early block $b\in\mathsf E$,
\begin{equation}\label{eq:early-interval-lower}
  |J\cap H_b|\geq c h|J|.
\end{equation}

\item For every integer interval $J\subset[n]$ with $|J|\geq cM$,
\begin{equation}\label{eq:tail-interval-upper}
  |J\cap H_*|\leq C\bigl(\rho|J|+\log n\bigr).
\end{equation}
Moreover,
\begin{equation}\label{eq:tail-total-upper}
  m_*\leq Cn\rho.
\end{equation}

\item Consequently, for every finite source row $a$,
\begin{align}
 N_{ab}&\geq chm_a &&(b\in\mathsf E),
 \label{eq:early-cell-lower}\\
 N_{a*}&\leq C(\rho m_a+\log n).
 \label{eq:tail-cell-upper}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
For a finite block $B_a=(u,u+\ell]$ and any label $i$,
\begin{align*}
 \Pp(X_i\in B_a)
 &=e^{-\theta_i u}(1-e^{-\theta_i\ell})\\
 &\geq e^{-\kappa T}(1-e^{-\ell})
 \geq c\delta^{1/4}h
 =c\delta^{1/2}.
\end{align*}
Thus $\E m_a\geq cM$, and~\eqref{eq:chernoff-lower}, followed by a
union bound over $d$, proves~\eqref{eq:finite-row-lower} with failure
probability at most $d e^{-cM}=o(1)$.

If $b$ is early, then uniformly in $i$,
\[
  \Pp(X_i\in B_b)\geq e^{-\kappa\tau_0}(1-e^{-\ell})\geq ch.
\]
For a fixed interval $J$ with $|J|\geq cM$, the expected value of
$|J\cap H_b|$ is at least $ch|J|$.  The lower Chernoff bound and a union
bound over at most $n^2d_{\mathrm E}$ pairs $(J,b)$ prove
\eqref{eq:early-interval-lower}, because
\begin{equation}\label{eq:hM-large}
  hM=n\delta^{3/4}=n^{1/4}K^{3/4}\gg\log n.
\end{equation}
Here $K\geq r_-\to\infty$.

For the tail, $\Pp(X_i>T)=e^{-\theta_iT}\leq e^{-T}=\rho$.  For a fixed
$J$,~\eqref{eq:chernoff-upper} with
$\mu\leq\rho|J|$ and $x=4\log n$ gives
\[
 \Pp\bigl(|J\cap H_*|\geq \mathrm e\rho|J|+4\log n\bigr)\leq n^{-4}.
\]
A union bound over at most $n^2$ intervals gives
\eqref{eq:tail-interval-upper}.  Applying the same estimate to
$J=[n]$ proves~\eqref{eq:tail-total-upper}, since
$n\rho\gg\log n$ under~\eqref{eq:parameters}.

Finally, each $Q_a$ is an integer interval of length $m_a\geq cM$.
Applying~\eqref{eq:early-interval-lower} and
\eqref{eq:tail-interval-upper} to $J=Q_a$ gives
\eqref{eq:early-cell-lower} and~\eqref{eq:tail-cell-upper}.  The three
union bounds above, together with~\eqref{eq:d-e-bounds}, give
\eqref{eq:environment-failure}.
\end{proof}

\section{Finite-endpoint mixing relative to the coarse environment}
\label{sec:endpoint}

Let $U_n:=\Unif([n])$.  Let $I_1,\dots,I_q$ be independent $U_n$
labels, independent of the clocks, and for
$\mathbf r=(r_1,\dots,r_q)\in[r_-,r_+]^q$ put
\begin{equation}\label{eq:endpoint-vector}
 E_\ell(\mathbf r):=\sigma_n^{r_\ell}(I_\ell),
 \qquad 1\leq\ell\leq q.
\end{equation}

\begin{definition}[Admissible terminal depth]
\label{def:admissible-depth}
A deterministic integer sequence $m=m_n$ is \emph{admissible} for the
window $[r_-,r_+]$ if, for all sufficiently large $n$,
\begin{equation}\label{eq:m-window-general}
 1\le m\le \frac{r_-}{3},
\end{equation}
and
\begin{equation}\label{eq:m-admissible}
 m\longrightarrow\infty,
 \qquad mh\longrightarrow0,
 \qquad m\rho\longrightarrow0,
 \qquad \frac{m^2}{M}\longrightarrow0,
 \qquad \frac{m\log n}{M}\longrightarrow0,
 \qquad \frac{m}{hM}\longrightarrow0.
\end{equation}
\end{definition}

\begin{proposition}[Free-depth finite-endpoint mixing in mean conditional total variation]
\label{prop:endpoint-mixing}
Let $m$ be any admissible terminal depth.  For every fixed $q\geq1$, with
the coarse block sigma-field $\cH$ constructed in
Section~\ref{sec:environment} using $K=q r_+$,
\begin{equation}\label{eq:coarse-conditional-TV}
 \Delta_{n,q}:=
 \sup_{\mathbf r\in[r_-,r_+]^q}
 \E\left[
  \left\|
   \cL\left(
    (E_1(\mathbf r),\dots,E_q(\mathbf r))
    \ \middle|\ \cH,I_1,\dots,I_q
   \right)
   -U_n^{\otimes q}
  \right\|_{\TV}
 \right]
 \longrightarrow0.
\end{equation}
More quantitatively, there are constants $c,C>0$, depending only on
$\kappa,q$ and $\tau_0$, such that
\begin{align}
 \Delta_{n,q}\le C\bigg[&
 (1-\alpha)^{m-1}
 +mh+\frac{m^2}{M}
 +m\rho+\frac{m\log n}{M}
 +\rho+\delta+\delta^{1/2}L_\delta
 \notag\\
 &+h^{-1}L_\delta e^{-cM}
 +n^2h^{-1}e^{-chM}
 +n^{-2}
 \bigg].
 \label{eq:free-depth-global-bound}
\end{align}
Here $\alpha>0$ is the Doeblin constant in
Lemma~\ref{lem:reset-mixing}.
\end{proposition}

\begin{corollary}[Square-root-depth specialization]
\label{cor:sqrt-depth}
The choice
\begin{equation}\label{eq:m-window}
 m=\left\lfloor
 \min\left\{\frac{r_-}{3},\sqrt{L_\delta}\right\}
 \right\rfloor
\end{equation}
is admissible and therefore recovers the qualitative endpoint theorem.
\end{corollary}

\begin{proof}
Both entries in the minimum tend to infinity.  Since
$m\le\sqrt{L_\delta}$ and
$x^c\sqrt{\log(1/x)}\to0$ as $x\downarrow0$ for every $c>0$, one has
$mh\to0$ and $m\rho\to0$.  Also
$M=\sqrt{nK}\ge\sqrt{nr_-}$ and $m\le\sqrt{\log n}$, so
\[
 \frac{m^2}{M}\le\frac{\log n}{\sqrt{nr_-}}\to0,
 \qquad
 \frac{m\log n}{M}\le
 \frac{(\log n)^{3/2}}{\sqrt{nr_-}}\to0.
\]
Finally,
$hM=n\delta^{3/4}=n^{1/4}K^{3/4}$, whence
$m/(hM)\le\sqrt{\log n}/(n^{1/4}K^{3/4})\to0$.
\end{proof}

\begin{remark}[Conditioning level]
Since the roots are independent of $\cH$ and have law $U_n^{\otimes q}$,
Proposition~\ref{prop:endpoint-mixing} is equivalently the statement
\[
 \sup_{\mathbf r\in[r_-,r_+]^q}
 \E\left\|
  \cL\left(
   (I_1,\dots,I_q,E_1(\mathbf r),\dots,E_q(\mathbf r))
   \ \middle|\ \cH
  \right)-U_n^{\otimes 2q}
 \right\|_{\TV}\longrightarrow0.
\]
The estimate is conditional only on the coarse environment, in mean over
that environment.  It is not a quenched statement conditional on all
exact clocks, under which every endpoint is deterministic.
\end{remark}

The proof occupies the rest of the section.  Fix an arbitrary admissible
terminal depth $m$.  The bound $m\le r_-/3$ makes every prefix length
$k_\ell=r_\ell-m$ nonnegative and leaves at least two thirds of each
observed orbit in the frozen prefix.  We use repeatedly the admissibility
condition
\begin{equation}\label{eq:m-over-hM}
 \frac{m}{hM}\longrightarrow0.
\end{equation}
Since $h\le1$, this also implies $m/M\to0$.

\subsection{Prefix depletion is negligible}

For each root $I_\ell$, write
$v_{\ell,t}=\sigma_n^t(I_\ell)$ and put $k_\ell=r_\ell-m$.
The following counts involve only the prefixes of length $k_\ell$:
\begin{align*}
 V_a&:=\sum_{\ell=1}^q\sum_{t=0}^{k_\ell-1}
       \1_{\{v_{\ell,t}\in H_a\}},\\
 U_{ab}&:=\sum_{\ell=1}^q\sum_{t=0}^{k_\ell-1}
       \1_{\{v_{\ell,t}\in H_a,\ v_{\ell,t+1}\in H_b\}}.
\end{align*}
Define the prefix-depletion event
\begin{equation}\label{eq:D-event}
 \cD_{n,\mathbf r}:=
 \left\{V_a\leq\frac{m_a}{4}\ \forall a\leq d\right\}
 \cap
 \left\{U_{ab}\leq\frac{N_{ab}}2\
       \ \forall a\leq d,\ b\in\mathsf E\right\}.
\end{equation}

\begin{lemma}[The prefix-depletion event is likely]
\label{lem:depletion-stopping}
Uniformly in $r_\ell\in[r_-,r_+]$,
\begin{equation}\label{eq:D-probability}
 \Pp(\cD_{n,\mathbf r}^c)
 \le C_q\left[
 \delta^{3/4}L_\delta
 +\delta^{1/2}L_\delta
 \right]=o(1).
\end{equation}
\end{lemma}

\begin{proof}
Conditional on the full permutation, $v_{\ell,t}=\sigma_n^t(I_\ell)$ is
uniform on $[n]$ for every fixed $(\ell,t)$.  Hence
\[
  \E(V_a\mid\sigma_n,X)=\frac{(\sum_\ell k_\ell)m_a}{n}
  \leq\frac{Km_a}{n}.
\]
Markov's inequality gives
\[
  \Pp(V_a>m_a/4\mid\sigma_n,X)\leq4K/n=4\delta.
\]
Similarly,
\[
 \#\{x\in H_a:\sigma_n(x)\in H_b\}
 =|Q_a\cap H_b|=N_{ab},
\]
so
\[
 \E(U_{ab}\mid\sigma_n,X)\leq\frac{KN_{ab}}n,
 \qquad
 \Pp(U_{ab}>N_{ab}/2\mid\sigma_n,X)\leq2\delta.
\]
A union bound, together with~\eqref{eq:d-e-bounds}, gives
\[
 \Pp(\cD_{n,\mathbf r}^c\mid\sigma_n,X)
 \leq4d\delta+2d d_{\mathrm E}\delta
 \leq C\left(
   \delta^{3/4}L_\delta
   +\delta^{1/2}L_\delta
 \right)=o(1).
\]
\end{proof}

\subsection{The frozen residual rows}

Expose, for every $\ell$, the prefix
\[
 v_{\ell,0}\to v_{\ell,1}\to\cdots\to v_{\ell,r_\ell-m}.
\]
We declare failure if a path closes or if two exposed path segments
intersect.  By~\eqref{eq:local-root-escape}, the closure probability is
at most $q\zeta_n$.  Lemma~\ref{lem:segment-intersection} and a union
bound over pairs give an intersection probability at most
$Cq^2r_+/n$.  Thus the total failure probability is $o(1)$, uniformly in
the chosen lengths.  On its complement the exposed prefixes are
vertex-disjoint directed paths.

For every block $a$, let $S_a^0\subset H_a$ be the unexposed sources and
$T_a^0\subset Q_a$ the unused targets after the prefixes have been
exposed.  Every exposed edge from a source in $H_a$ uses a target in
$Q_a$, so
\begin{equation}\label{eq:residual-square}
  |S_a^0|=|T_a^0|=:m_a^0.
\end{equation}
Put $S^0=\bigcup_aS_a^0$, $T^0=\bigcup_aT_a^0$, and
$N_0=|S^0|=|T^0|$.  Since the prefixes are disjoint open paths,
\begin{equation}\label{eq:symmetric-difference}
 T^0\setminus S^0=\{I_1,\dots,I_q\},
 \qquad
 S^0\setminus T^0
 =\{v_{1,r_1-m},\dots,v_{q,r_q-m}\}.
\end{equation}
In particular both differences have cardinality $q$.

Define residual cells
\begin{equation}\label{eq:residual-cells}
  N_{ab}^0:=|T_a^0\cap S_b^0|.
\end{equation}

\begin{lemma}[Residual core estimates]
\label{lem:residual-core}
On $\cG_n\cap\cD_{n,\mathbf r}$, and on the event that the prefixes are disjoint,
for all sufficiently large $n$:
\begin{align}
 m_a^0&\geq\frac34m_a\geq cM
 &&(a\leq d),
 \label{eq:residual-row-lower}\\
 N_{ab}^0&\geq chm_a^0
 &&(a\leq d,\ b\in\mathsf E),
 \label{eq:residual-early-cell}\\
 \frac{N_{a*}^0}{m_a^0}
 &\leq C\left(\rho+\frac{\log n}{M}\right)
 &&(a\leq d),
 \label{eq:residual-tail-cell}\\
 p_*^0:=\frac{m_*^0}{N_0}&\leq C\rho.
 \label{eq:residual-tail-mass}
\end{align}
\end{lemma}

\begin{proof}
The number of prefix sources removed from row $a$ is at most $V_a$, so
\eqref{eq:residual-row-lower} follows from~\eqref{eq:D-event} and
Lemma~\ref{lem:good-environment}.

A target deleted from the initial cell $Q_a\cap H_b$ is counted by
$U_{ab}$.  Passing from $H_b$ to the residual source set $S_b^0$ can
remove additional labels from $T_a^0\cap H_b$ only when a label has been
used as a source but not as a target.  By~\eqref{eq:symmetric-difference}
there are only $q$ such labels.  Hence
\[
 N_{ab}^0\geq N_{ab}-U_{ab}-q\geq \frac{N_{ab}}2-q.
\]
On $\cG_n$, $N_{ab}\geq chm_a\geq chM$, and $hM\to\infty$ by
\eqref{eq:hM-large}.  Thus, after changing $c$, this proves
\eqref{eq:residual-early-cell}.  The tail intersection can only decrease,
so $N_{a*}^0\leq N_{a*}$; combine
\eqref{eq:tail-cell-upper} with~\eqref{eq:residual-row-lower} to get
\eqref{eq:residual-tail-cell}.  Finally $m_*^0\leq m_*\leq Cn\rho$ and
$N_0=n-O(K)=n(1-o(1))$, proving~\eqref{eq:residual-tail-mass}.
\end{proof}

\subsection{The reset kernel}

We first isolate the deterministic comparison mechanism used below.

\begin{lemma}[Adaptive Doeblin comparison]
\label{lem:adaptive-doeblin}
Let $P$ be a Markov kernel on a finite or countable state space such that,
for some $\alpha\in(0,1]$,
\begin{equation}\label{eq:abstract-contraction}
 \|\mu P-\mu'P\|_{\TV}
 \leq(1-\alpha)\|\mu-\mu'\|_{\TV}
\end{equation}
for all probability measures $\mu,\mu'$.  If $p$ satisfies
$\|pP-p\|_{\TV}\leq\zeta$, then for every probability measure $\mu$ and
$j\geq0$,
\begin{equation}\label{eq:abstract-mixing}
 \|\mu P^j-p\|_{\TV}
 \leq (1-\alpha)^j\|\mu-p\|_{\TV}+\frac{\zeta}{\alpha}.
\end{equation}
Suppose in addition that an adapted process $(Y_t)_{t=0}^j$ can be
coupled to a $P$-chain $(Z_t)_{t=0}^j$ with the same initial law so that
\[
 \Pp(Y_t\ne Z_t\text{ for some }t\leq j)\leq\beta_j.
\]
Then
\begin{equation}\label{eq:abstract-adaptive-mixing}
 \|\cL(Y_j)-p\|_{\TV}
 \leq\beta_j+(1-\alpha)^j+\frac{\zeta}{\alpha}.
\end{equation}
If, before the first disagreement, the conditional probability of a new
disagreement at transition $t$ is at most $\eta_t$, then one may take
$\beta_j\leq\sum_{t=0}^{j-1}\eta_t$.
\end{lemma}

\begin{proof}
Writing $d_j=\|pP^j-p\|_{\TV}$,~\eqref{eq:abstract-contraction} gives
$d_{j+1}\leq(1-\alpha)d_j+\zeta$ and $d_0=0$.  Hence
$d_j\leq\zeta/\alpha$.  Combining this with
\[
 \|\mu P^j-pP^j\|_{\TV}
 \leq(1-\alpha)^j\|\mu-p\|_{\TV}
\]
proves~\eqref{eq:abstract-mixing}.  The coupling inequality gives
$\|\cL(Y_j)-\cL(Z_j)\|_{\TV}\leq\beta_j$, which proves
\eqref{eq:abstract-adaptive-mixing}.  The final assertion follows by a
union bound over the successive conditional coupling failures.
\end{proof}

Let the state space be $\cS=\{1,\dots,d,*\}$.  Let $\nu$ be the uniform
probability measure on the early states $\mathsf E$.  If $m_a^0>0$, put
\[
 d_a^0:=\frac{|T_a^0\setminus S^0|}{m_a^0}
\]
and define
\begin{equation}\label{eq:completed-kernel}
  \widehat P^0_{ab}
  :=\frac{N_{ab}^0}{m_a^0}+d_a^0\nu_b.
\end{equation}
The matrix $(N_{ab}^0/m_a^0)_b$ is substochastic: the missing targets are
exactly the roots lying in the rank row $T_a^0$, and they cannot serve as
new sources.  Thus~\eqref{eq:completed-kernel} is stochastic.  If
$m_a^0=0$, set $\widehat P^0(a,\cdot)=\nu(\cdot)$.  Finally define the
\emph{reset kernel} $\overline P^0$ by
\begin{equation}\label{eq:reset-kernel}
  \overline P^0(a,\cdot)=
  \begin{cases}
    \widehat P^0(a,\cdot),&a\leq d,\\
    \nu(\cdot),&a=*.
  \end{cases}
\end{equation}
Let
\begin{equation}\label{eq:p0-def}
  p_a^0:=\frac{m_a^0}{N_0}.
\end{equation}
For later use, let $\lambda_a^0=\Unif(T_a^0)$ when $m_a^0>0$; if
$m_a^0=0$, choose $\lambda_a^0$ arbitrarily.

\begin{lemma}[Doeblin minorization and approximate invariance]
\label{lem:reset-mixing}
On the event of Lemma~\ref{lem:residual-core}, there is a constant
$\alpha=\alpha(\kappa,\tau_0)>0$ such that
\begin{equation}\label{eq:global-minorization}
  \overline P^0(a,\cdot)\geq\alpha\nu(\cdot)
  \qquad(a\in\cS).
\end{equation}
Moreover,
\begin{equation}\label{eq:approx-invariance}
  \|p^0\overline P^0-p^0\|_{\TV}
  \leq C\left(\rho+\frac{q}{N_0}\right).
\end{equation}
Consequently, for every state $a$ and every $j\geq0$,
\begin{equation}\label{eq:reset-mixing-bound}
 \|\delta_a(\overline P^0)^j-p^0\|_{\TV}
 \leq
 (1-\alpha)^j
 +C\left(\rho+\frac{q}{N_0}\right).
\end{equation}
\end{lemma}

\begin{proof}
For finite $a$ and early $b$,~\eqref{eq:residual-early-cell} gives
$\widehat P^0_{ab}\geq ch$.  Since
$d_{\mathrm E}=|\mathsf E|\geq c/h$, there is a constant $\alpha>0$ for
which $ch\geq\alpha/d_{\mathrm E}=\alpha\nu_b$.  The tail row equals
$\nu$, so~\eqref{eq:global-minorization} follows.

Let
\[
 r_a=|T_a^0\setminus S^0|,
 \qquad
 e_b=|S_b^0\setminus T^0|.
\]
By~\eqref{eq:symmetric-difference}, $\sum_ar_a=\sum_be_b=q$.  For every
$b$,
\begin{align*}
 (p^0\widehat P^0)_b
 &=\frac1{N_0}\sum_aN_{ab}^0
   +\frac1{N_0}\sum_ar_a\nu_b\\
 &=\frac{|S_b^0\cap T^0|}{N_0}+\frac{q}{N_0}\nu_b,
\end{align*}
whereas
\[
  p_b^0=\frac{|S_b^0\cap T^0|+e_b}{N_0}.
\]
It follows that
$\|p^0\widehat P^0-p^0\|_{\TV}\leq q/N_0$.  Replacing only the tail row
of $\widehat P^0$ by $\nu$ changes the product measure by at most
$p_*^0$ in total variation.  Use~\eqref{eq:residual-tail-mass} to obtain
\eqref{eq:approx-invariance}.

The minorization gives
\begin{equation}\label{eq:doeblin-contraction}
 \|\mu\overline P^0-\mu'\overline P^0\|_{\TV}
 \leq(1-\alpha)\|\mu-\mu'\|_{\TV},
\end{equation}
since every row can be written as
$\alpha\nu+(1-\alpha)Q_a$.  Apply
Lemma~\ref{lem:adaptive-doeblin} with
$P=\overline P^0$, $p=p^0$, and
$\zeta=C(\rho+q/N_0)$.  Since $\alpha$ is bounded away from zero, its
factor is absorbed into $C$, proving~\eqref{eq:reset-mixing-bound}.
\end{proof}

\subsection{Residual-set invariant during terminal exposure}

After $u$ compatible terminal-window edges have been exposed, let
$S^{(u)}$ and $T^{(u)}$ be the current global residual source and target
sets.  For each $\ell$, let $\xi_\ell^{(u)}$ be the current tip of the
$\ell$th path: initially
$\xi_\ell^{(0)}=v_{\ell,r_\ell-m}$; whenever an edge of that terminal
window is exposed, replace its current tip by the newly chosen target.
A terminal history is called \emph{compatible} if no chosen target is an
already exposed root and all exposed assignments remain consistent.

\begin{lemma}[Evolving residual-set invariant]
\label{lem:evolving-residual-invariant}
After every compatible terminal history,
\begin{equation}\label{eq:evolving-residual-invariant}
  T^{(u)}\setminus S^{(u)}=\{I_1,\dots,I_q\},
  \qquad
  S^{(u)}\setminus T^{(u)}
  =\{\xi_1^{(u)},\dots,\xi_q^{(u)}\}.
\end{equation}
Consequently,
\begin{equation}\label{eq:present-target-current-source}
  T^{(u)}\cap\bigl(S^0\setminus S^{(u)}\bigr)=\varnothing.
\end{equation}
In particular, every currently available target that lies in $S^0$ is
also a currently available source.
\end{lemma}

\begin{proof}
At $u=0$,~\eqref{eq:evolving-residual-invariant} is exactly
\eqref{eq:symmetric-difference}.  Suppose it holds before exposing an
edge from the current tip $x=\xi_\ell^{(u)}$.  Then
$x\in S^{(u)}\setminus T^{(u)}$.  Compatibility excludes targets in
$T^{(u)}\setminus S^{(u)}$, which are precisely the roots by the
induction hypothesis.  Hence the chosen target $y$ lies in
$S^{(u)}\cap T^{(u)}$.  Passing to
$S^{(u+1)}=S^{(u)}\setminus\{x\}$ and
$T^{(u+1)}=T^{(u)}\setminus\{y\}$ replaces the tip $x$ by $y$ and leaves
the root defect unchanged.  This proves the induction.  Finally, any
point of the left side of~\eqref{eq:present-target-current-source} would
belong to $T^{(u)}\setminus S^{(u)}$ and to $S^0$, but the former set is
the root set and the roots lie in $T^0\setminus S^0$.
\end{proof}

\subsection{Adaptive comparison during the terminal window}

The rows remaining after the prefixes are still independent permanental
matchings by Lemma~\ref{lem:permanental-rows}.  During all $q$ terminal
windows together, at most $qm$ further source-target pairs are exposed.
Let $\cF_{\mathrm{pre}}$ be the sigma-field generated by $\cH$, the
roots, and all exact source-target assignments in the frozen prefixes.

\begin{lemma}[One terminal endpoint is almost uniform]
\label{lem:terminal-uniform}
Condition on a realization of $\cF_{\mathrm{pre}}$ corresponding to a
compatible, disjoint prefix history on which $\cG_n\cap\cD_{n,\mathbf r}$ holds.
Condition further on any previously exposed compatible terminal history.
Consider one of the remaining terminal windows and suppose its starting
row is finite.  Then its endpoint after the $m$ remaining edges is at
total-variation distance at most $\eps_{n,q}$ from $U_n$, where
\begin{align}
 \eps_{n,q}\leq C_q\bigg[&
 (1-\alpha)^{m-1}
 +mh+\frac{m^2}{M}
 +m\rho+\frac{m\log n}{M}
 +\rho+\frac Kn
 \bigg].
 \label{eq:epsilon-terminal}
\end{align}
The bound is uniform in the previously exposed compatible history and in
the chosen lengths.
\end{lemma}

\begin{proof}
We compare a stopped version of the actual row process to the fixed reset
chain $\overline P^0$.  The stopped process enters a cemetery state
$\dagger$ if an intermediate edge chooses a target in
$T^{(u)}\setminus S^{(u)}$, equivalently one of the exposed roots.
Whenever this happens, complete the stopped transition artificially by
an independent draw from $\nu$, but mark the completion as a coupling
failure.

Suppose the current source is in a finite row $a$, and put
$T_a^{(u)}:=T^{(u)}\cap T_a^0$.  At most $qm$ targets have been removed
from $T_a^0$; by~\eqref{eq:residual-row-lower} and
\eqref{eq:m-over-hM},
$|T_a^{(u)}|\geq m_a^0-qm\geq cM$ for all large $n$.  Moreover,
\[
  \|\Unif(T_a^{(u)})-\Unif(T_a^0)\|_{\TV}
  \leq \frac{qm}{m_a^0}\leq C_q\frac mM.
\]
By hereditary flatness, Lemma~\ref{lem:flatness}, the actual one-edge law
is at distance at most $Ch$ from $\Unif(T_a^{(u)})$.  By
Lemma~\ref{lem:evolving-residual-invariant}, every target in
$T_a^{(u)}\cap S^0$ is still a current source, so pushing such a target
to its source-row label is well defined.  A uniform target in
$T_a^0\cap S_b^0$ produces state $b$, whereas a uniform target in
$T_a^0\setminus S^0$ is reset according to $\nu$; this is exactly
$\widehat P^0(a,\cdot)$.  The latter defect set consists of the roots
lying in row $a$ and has cardinality at most $q$.  By the upper bound in
\eqref{eq:flat-marginal},
\[
  \Pp(\dagger\mid\text{current history})
  \leq \frac{e^{\kappa h}q}{|T_a^{(u)}|}
  \leq \frac{C_q}{M}.
\]
Consequently, by the preceding total-variation comparisons and data
processing, the completed actual next-row law can be coupled to
$\widehat P^0(a,\cdot)$, while charging every cemetery completion as
failure, with total one-step error
\begin{equation}\label{eq:one-step-adaptive-error}
  \eta_{n,q}\leq C_q\left(h+\frac mM\right).
\end{equation}

For a finite row,~\eqref{eq:residual-tail-cell} and the fact that the
completion in~\eqref{eq:completed-kernel} is supported on early states
give
\begin{equation}\label{eq:finite-tail-probability}
  \widehat P^0(a,*)
  \leq C\left(\rho+\frac{\log n}{M}\right)=:\tau_n.
\end{equation}
Couple each completed transition maximally to the reset chain while the
common state is finite.  Declare failure at a mismatch, at a cemetery
completion, or upon a move to the tail state.  Over the first $m-1$ row
transitions, the failure probability is at most
\begin{equation}\label{eq:coupling-failure}
  (m-1)(\eta_{n,q}+\tau_n).
\end{equation}
Before the first failure, the completed actual row process and the reset
chain agree.  Lemma~\ref{lem:adaptive-doeblin}, with
$\beta_{m-1}\leq(m-1)(\eta_{n,q}+\tau_n)$, therefore couples the
completed actual row after $m-1$ transitions to a reference row
$A_0\sim p^0$ with failure probability at most
\[
 (m-1)(\eta_{n,q}+\tau_n)
 +(1-\alpha)^{m-1}
 +C\left(\rho+\frac q{N_0}\right).
\]
  If $A_0=a\leq d$ and the coupling has not failed,
hereditary flatness and the deletion of at most $qm$ frozen targets show
that the final target law is within $C_q(h+m/M)$ of $\lambda_a^0$.  A
final hit on an exposed root is marked as failure and is absorbed in the
same bound.  If $A_0=*$, draw an auxiliary target from $\lambda_*^0$ and
mark the tail-row event as failure.  The reference target law is then
exactly
\begin{equation}\label{eq:uniform-mixture}
  \sum_a p_a^0\lambda_a^0=\Unif(T^0).
\end{equation}
The tail-row completion costs $p_*^0=O(\rho)$ by
\eqref{eq:residual-tail-mass}.  Finally, $|[n]\setminus T^0|\leq K$, so
\begin{equation}\label{eq:uniform-residual-full}
  \|\Unif(T^0)-U_n\|_{\TV}\leq K/n.
\end{equation}
Combining~\eqref{eq:one-step-adaptive-error}--\eqref{eq:uniform-residual-full},
using $q/N_0\leq C_qK/n$, gives~\eqref{eq:epsilon-terminal}.  Its
convergence to zero follows from Definition~\ref{def:admissible-depth} and
$K/n=\delta\to0$.
\end{proof}

\begin{corollary}[Linear-depth polynomial finite-endpoint mixing]
\label{cor:linear-depth}
Let $L=\log n$.  Fix $q\ge1$ and $Q>0$.  There is
$A=A(\kappa,q,Q,\tau_0)<\infty$ such that, whenever
\[
 L^3\le r_-\le r_+\le \frac{n}{L^A},
\]
the choice
\begin{equation}\label{eq:m-linear-depth}
 m=\left\lfloor L_\delta\right\rfloor
\end{equation}
is admissible and
\begin{align}
 \eps_{n,q}&\le C_{\kappa,q,Q}L^{-Q},
 \label{eq:epsilon-terminal-polynomial}\\
 \Delta_{n,q}&\le C_{\kappa,q,Q}L^{-Q}.
 \label{eq:endpoint-polynomial}
\end{align}
The conditional product bound in
Corollary~\ref{cor:several-terminal} is at most
$C_{\kappa,q,Q}L^{-Q}$ as well.
\end{corollary}

\begin{proof}
Since $r_-\ge L^3$ and $L_\delta\le L+O_q(1)$, one has
$m\le r_-/3$ for all large $n$.  Also
\[
 (1-\alpha)^{m-1}\le C\delta^{c},
 \qquad
 mh\le C(1+L_\delta)\delta^{1/4},
 \qquad
 m\rho\le C(1+L_\delta)\delta^{1/(4\kappa)}
\]
for a constant $c=c(\kappa,\tau_0)>0$.  Furthermore,
$M=\sqrt{nK}\ge c_q\sqrt n\,L^{3/2}$ and
$m\le L+O_q(1)$, so
\[
 \frac{m^2+m\log n}{M}\le C_q\frac{L^{1/2}}{\sqrt n},
 \qquad
 \frac{m}{hM}\le C_q\frac{1}{n^{1/4}L^{5/4}}.
\]
Thus $m$ is admissible.  Since
$\delta=qr_+/n\le qL^{-A}$, equation~\eqref{eq:epsilon-terminal}
gives~\eqref{eq:epsilon-terminal-polynomial} after choosing $A$
sufficiently large.

For the global estimate, Corollary~\ref{cor:root-crude} gives
$\zeta_n\le C_\kappa r_+/n$.  The depletion term is
$O_q(\delta^{1/2}L_\delta)$ by
Lemma~\ref{lem:depletion-stopping}.  The environment error in
\eqref{eq:environment-failure} is smaller than every fixed power of
$L^{-1}$ uniformly in the stated range, because
$M\ge c_q\sqrt n\,L^{3/2}$ and
$hM=n\delta^{3/4}\ge c_q n^{1/4}L^{9/4}$.
Substituting these estimates into
\eqref{eq:free-depth-global-bound} proves
\eqref{eq:endpoint-polynomial} after increasing $A$ once more.
\end{proof}

\begin{corollary}[Several terminal endpoints]
\label{cor:several-terminal}
On the $\cF_{\mathrm{pre}}$-measurable event that the prefix history is
compatible and disjoint, $\cG_n\cap\cD_{n,\mathbf r}$ holds, and all
terminal-window starting rows are finite, the regular conditional law
satisfies
\begin{equation}\label{eq:conditional-product-TV}
 \left\|
 \cL\left(
   \bigl(\sigma_n^{r_\ell}(I_\ell)\bigr)_{\ell=1}^q
   \ \middle|\ \cF_{\mathrm{pre}}
 \right)
 -\Unif([n])^{\otimes q}
 \right\|_{\TV}
 \leq q\eps_{n,q}.
\end{equation}
Equivalently, the endpoint vector can be coupled to a product-uniform
vector $(J_1,\dots,J_q)$ that is independent of
$\cF_{\mathrm{pre}}$, with failure probability at most $q\eps_{n,q}$.
\end{corollary}

\begin{proof}
Expose the terminal windows successively and apply
Lemma~\ref{lem:terminal-uniform} conditionally at each stage.  Its
estimates are uniform in every previously exposed compatible terminal
history.  Across all windows at most $qm$ additional assignments are
exposed; by~\eqref{eq:m-over-hM}, these deletions cannot destroy the
row-size or early-cell margins obtained after the prefixes.  On the
success event, Lemma~\ref{lem:evolving-residual-invariant} preserves the
residual-set bookkeeping needed for the next window.  Every hit on an
exposed root, including on a final edge, is already charged as a
coupling failure in Lemma~\ref{lem:terminal-uniform}.  At stage $\ell$,
use a fresh uniform coordinate independent of
$\cF_{\mathrm{pre}}$ and of the preceding coordinates.  The sequential
coupling and a union bound prove~\eqref{eq:conditional-product-TV}.
\end{proof}

\subsection{Averaging down to the coarse environment}

\begin{proof}[Proof of Proposition~\ref{prop:endpoint-mixing}]
Fix $\mathbf r\in[r_-,r_+]^q$ and abbreviate
$E_\ell=E_\ell(\mathbf r)$.  Let $\Gamma_{n,\mathbf r}$ be the
$\cF_{\mathrm{pre}}$-measurable event that the frozen prefixes are open
and pairwise disjoint, $\cG_n\cap\cD_{n,\mathbf r}$ holds, and every terminal-window
starting row is finite.  Put
\[
 d_{n,q}:=\sup_{\mathbf r\in[r_-,r_+]^q}\Pp(\cD_{n,\mathbf r}^c).
\]
By Lemma~\ref{lem:depletion-stopping},
\[
 d_{n,q}\le C_q\left[
 \delta^{3/4}L_\delta
 +\delta^{1/2}L_\delta
 \right].
\]
The estimates above and a union bound give
\begin{equation}\label{eq:good-prefix-complement}
 \sup_{\mathbf r}\Pp(\Gamma_{n,\mathbf r}^c)
 \leq q\zeta_n+Cq^2\frac{r_+}{n}
      +\Pp(\cG_n^c)+d_{n,q}+q\rho.
\end{equation}
For the last term, conditional on the full clocks and permutation each
$v_{\ell,k_\ell}$ is uniform on $[n]$, while
$\E(m_*/n)\leq\rho$.

On $\Gamma_{n,\mathbf r}$, Corollary~\ref{cor:several-terminal} gives
\[
 \left\|
  \cL(E_1,\dots,E_q\mid\cF_{\mathrm{pre}})-U_n^{\otimes q}
 \right\|_{\TV}
 \leq q\eps_{n,q};
\]
on its complement the distance is at most one.  Since
$\sigma(\cH,I_1,\dots,I_q)\subset\cF_{\mathrm{pre}}$, convexity of total
variation under conditional averaging yields
\begin{align*}
 &\left\|
  \cL(E_1,\dots,E_q\mid\cH,I_1,\dots,I_q)-U_n^{\otimes q}
 \right\|_{\TV}\\
 &\qquad\leq
 \E\left[
  \left\|
   \cL(E_1,\dots,E_q\mid\cF_{\mathrm{pre}})-U_n^{\otimes q}
  \right\|_{\TV}
  \ \middle|\ \cH,I_1,\dots,I_q
 \right].
\end{align*}
Taking expectations, then the supremum over $\mathbf r$, gives
\begin{align}
 \Delta_{n,q}\leq{}&q\eps_{n,q}+q\zeta_n
 +Cq^2\frac{r_+}{n}+\Pp(\cG_n^c)+d_{n,q}+q\rho.
 \label{eq:endpoint-TV-global-error}
\end{align}
Use~\eqref{eq:zeta-quantitative} and $K/n=\delta$ to absorb the
short-root and intersection terms into $C_q\delta$.  Then substitute
\eqref{eq:epsilon-terminal}, \eqref{eq:environment-failure}, and
\eqref{eq:D-probability}; since
$\delta^{3/4}L_\delta\le\delta^{1/2}L_\delta$ for small $\delta$, this
is exactly~\eqref{eq:free-depth-global-bound}.  Every term tends to zero
by Definition~\ref{def:admissible-depth}, proving
\eqref{eq:coarse-conditional-TV}.
\end{proof}

\begin{corollary}[Bounded coarse observables]
\label{cor:bounded-coarse-observables}
Let
\[
 G_n=G_n(\cH;i_1,\dots,i_q,j_1,\dots,j_q)
\]
be a real- or complex-valued measurable function with
$\|G_n\|_\infty\leq B<\infty$ uniformly in $n$.  Let
$J_1,\dots,J_q$ be independent $U_n$ labels, independent of the clocks
and roots.  Then
\begin{align}
 \sup_{\mathbf r\in[r_-,r_+]^q}
 \big|&\E G_n(\cH;I_1,\dots,I_q,E_1(\mathbf r),\dots,E_q(\mathbf r))
 \nonumber\\
 &-\E G_n(\cH;I_1,\dots,I_q,J_1,\dots,J_q)\big|
 \leq 2B\Delta_{n,q}\longrightarrow0.
 \label{eq:bounded-coarse-decorrelation}
\end{align}
\end{corollary}

\begin{proof}
Condition on $\cH,I_1,\dots,I_q$ and use the dual bound
$|\int g\,\dd\mu-\int g\,\dd\nu|\leq2\|g\|_\infty
\|\mu-\nu\|_{\TV}$, then apply Proposition~\ref{prop:endpoint-mixing}.
\end{proof}

\subsection{Recovering observables of the exact clocks}

For each finite block choose a deterministic representative
$\bar t_a\in B_a$ and put $\bar X_i=\bar t_a$ for $i\in H_a$.  When
$i,j$ are in finite blocks, define
\begin{equation}\label{eq:coarse-log-R}
 \overline Z_{ij}:=-(\theta_i-\theta_j)(\bar X_j-\bar X_i).
\end{equation}
Then
\begin{equation}\label{eq:coarse-log-R-error}
 |\log R_{ij}-\overline Z_{ij}|\leq2\kappa h
\end{equation}
whenever both labels are finite.

\begin{corollary}[Bounded Lipschitz exact-clock observables]
\label{cor:bounded-exact-observables}
For $1\leq\ell\leq q$, let
$\psi_{n,\ell}:[n]^2\times\R\to\mathbb C$ satisfy, uniformly in
$n,\ell,i,j,z,z'$,
\begin{equation}\label{eq:psi-bounds}
 |\psi_{n,\ell}(i,j,z)|\leq B,
 \qquad
 |\psi_{n,\ell}(i,j,z)-\psi_{n,\ell}(i,j,z')|
 \leq L|z-z'|.
\end{equation}
Define
\[
 \Psi_{n,\ell}(i,j)
 :=\psi_{n,\ell}(i,j,\log R_{ij}).
\]
Then, uniformly in $\mathbf r\in[r_-,r_+]^q$,
\begin{align}
 \left|
 \E\prod_{\ell=1}^q\Psi_{n,\ell}(I_\ell,E_\ell(\mathbf r))
 -\E\prod_{\ell=1}^q\Psi_{n,\ell}(I_\ell,J_\ell)
 \right|
 &\longrightarrow0,
 \label{eq:exact-bounded-decorrelation}\\
 \left|
 \E\prod_{\ell=1}^q
 \left[
  \1_{\{L_n(I_\ell)>r_\ell\}}
  \Psi_{n,\ell}(I_\ell,E_\ell(\mathbf r))
 \right]
 -\E\prod_{\ell=1}^q\Psi_{n,\ell}(I_\ell,J_\ell)
 \right|
 &\longrightarrow0.
 \label{eq:exact-bounded-long-decorrelation}
\end{align}
The functions may depend on the deterministic rates and on arbitrary
bounded deterministic marks through their $(i,j)$ arguments.
\end{corollary}

\begin{proof}
Set
\[
 \overline\Psi_{n,\ell}(i,j)
 :=
 \begin{cases}
  \psi_{n,\ell}(i,j,\overline Z_{ij}),&i,j\notin H_*,\\
  0,&\text{otherwise}.
 \end{cases}
\]
The product of the $\overline\Psi_{n,\ell}$ is a bounded coarse
observable.  Corollary~\ref{cor:bounded-coarse-observables} therefore
replaces the actual endpoint vector by $(J_1,\dots,J_q)$.  On the event
that all labels are finite,~\eqref{eq:coarse-log-R-error},
\eqref{eq:psi-bounds}, and a telescoping product estimate show that the
coarse-to-exact replacement costs at most $C_{q,B,L,\kappa}h$.
Each root, actual endpoint, and fresh endpoint is marginally uniform on
$[n]$ conditional on the full permutation where appropriate, so the
probability that any required label lies in $H_*$ is $O_q(\rho)$.
This proves~\eqref{eq:exact-bounded-decorrelation}.  Finally, the
probability that one of the long-cycle indicators vanishes is at most
$q\zeta_n$, proving~\eqref{eq:exact-bounded-long-decorrelation}.
\end{proof}

\begin{corollary}[Truncated swap-factor decorrelation]
\label{cor:truncated-swap-decorrelation}
Fix $1\leq A_1,\dots,A_q<\infty$.  Uniformly in
$\mathbf r\in[r_-,r_+]^q$,
\begin{align}
 &\E\prod_{\ell=1}^q
 \left[
  \1_{\{L_n(I_\ell)>r_\ell\}}
  F_{A_\ell}(I_\ell,E_\ell(\mathbf r))
 \right]
 \nonumber\\
 &\hspace{25mm}
 -\E\prod_{\ell=1}^qF_{A_\ell}(I_\ell,J_\ell)
 \longrightarrow0.
 \label{eq:endpoint-decorrelation}
\end{align}
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:bounded-exact-observables} with
$\psi_{n,\ell}(i,j,z)=e^z\wedge A_\ell$, which is bounded by $A_\ell$
and $A_\ell$-Lipschitz.
\end{proof}

\begin{corollary}[Quantitative truncation-uniform observable interface]
\label{cor:quantitative-truncation-interface}
In the setting of Proposition~\ref{prop:endpoint-mixing}, fix $q\in\{1,2\}$
and use an admissible free terminal depth. Let $\mathcal G_{n,q}$ denote
the bracket on the right side of~\eqref{eq:free-depth-global-bound}.
For every truncation level $A\ge1$, which may depend on $n$, and every
$r\in[r_-,r_+]$, put
\[
 S_{n,r}^{(A)}=\sum_{i:L_n(i)>r}(R_{i,\sigma_n^r(i)}\wedge A),
 \qquad D_{n,A}=\frac1{n^2}\sum_{i,j}(R_{ij}\wedge A).
\]
The one-root construction gives
\begin{equation}\label{eq:truncation-uniform-first}
 \left|\E[S_{n,r}^{(A)}/n]-\E D_{n,A}\right|
 \le C_\kappa A\mathcal G_{n,1},
\end{equation}
and the two-root construction gives
\begin{equation}\label{eq:truncation-uniform-second}
 \left|\E[(S_{n,r}^{(A)}/n)^2]-\E D_{n,A}^2\right|
 \le C_\kappa A^2\mathcal G_{n,2}.
\end{equation}
The constants are independent of $A$. These are annealed observable
estimates, not an arbitrary-deletion quenched comparison.
\end{corollary}
\begin{proof}
The function $z\mapsto e^z\wedge A$ is bounded by $A$ and is
$A$-Lipschitz. On finite blocks,~\eqref{eq:coarse-log-R-error}
therefore bounds a one-factor coarsening error by $2\kappa Ah$.
A telescoping product bounds the two-factor error by $C_\kappa A^2h$.
Apply the quantitative comparison of
Proposition~\ref{prop:endpoint-mixing} to the bounded coarse test,
and then undo this coarsening. The tail-label exceptions have probability
$O_q(\rho)$. The internal root bound
in Corollary~\ref{cor:root-crude} gives
$\Pp\{L_n(I_\ell)\le r_+\}=O_\kappa(r_+/n)$.
Multiplying these probabilities by $A^q$ charges both kinds of exception
to the displayed bracket, since $h,\rho,r_+/n$ are already absorbed there.
All estimates remain linear in the one-factor bound and quadratic in the
two-factor bound, so no fixed-$A$ limiting argument is used.

Conditional on the clocks, independent uniform roots turn the selected
one-factor expectation into $S_{n,r}^{(A)}/n$ and the two-factor
expectation into $(S_{n,r}^{(A)}/n)^2$. Independent fresh uniform pairs
similarly give $D_{n,A}$ and $D_{n,A}^2$.
The fresh pairs share the clock environment: the latter quantity is
$\E D_{n,A}^2$, not $(\E D_{n,A})^2$. This proves both claims.
\end{proof}

\begin{corollary}[Untruncated swap-factor decorrelation below the moment threshold]
\label{cor:untruncated-swap-decorrelation}
If the fixed integer $q$ satisfies $q<\lambda_\kappa$, then uniformly in
$\mathbf r\in[r_-,r_+]^q$,
\begin{equation}\label{eq:untruncated-swap-decorrelation}
 \left|
 \E\prod_{\ell=1}^q
 \left[
  \1_{\{L_n(I_\ell)>r_\ell\}}
  R_{I_\ell,E_\ell(\mathbf r)}
 \right]
 -\E\prod_{\ell=1}^qR_{I_\ell,J_\ell}
 \right|
 \longrightarrow0.
\end{equation}
No factorization of the fresh-pair expectation is asserted.
\end{corollary}

\begin{proof}
Choose $p$ with $q<p<\lambda_\kappa$.  By
\eqref{eq:selected-p-moment} and~\eqref{eq:independent-p-moment}, every
actual selected factor and every fresh-pair factor is uniformly bounded
in $L^p$.  Generalized H\"older therefore makes each of the two products
uniformly integrable: for example, the contribution of
$\max_\ell Z_\ell>A$ is $O(A^{-(p-q)})$ after increasing the constant,
where $Z_\ell$ denotes the corresponding nonnegative factor.  Apply
Corollary~\ref{cor:truncated-swap-decorrelation} with all truncation
levels equal to $A$, then let first $n\to\infty$ and afterward
$A\to\infty$.
\end{proof}

\section{Concentration of the switching intensity}
\label{sec:switching-intensity}

Define the truncated intensity
\begin{equation}\label{eq:S-A-def}
  S_{n,r}^{(A)}
  :=\sum_{i:L_n(i)>r}F_A(i,\sigma_n^r(i)).
\end{equation}
Also put
\begin{equation}\label{eq:D-A-def}
  D_{n,A}:=\frac1{n^2}\sum_{i,j=1}^nF_A(i,j).
\end{equation}
Conditional on the clocks,
$D_{n,A}=\E(F_A(I,J)\mid X)$.

For completeness we record the elementary variance inequality used below.
If $Z=g(Y_1,\dots,Y_n)$ for independent inputs and $Z^{(k)}$ is obtained
by replacing $Y_k$ by an independent copy, then
\begin{equation}\label{eq:efron-stein-weak}
  \Var Z\leq\sum_{k=1}^n\E(Z-Z^{(k)})^2.
\end{equation}
Indeed, for $\cF_k=\sigma(Y_1,\dots,Y_k)$ and
$D_k=\E(Z\mid\cF_k)-\E(Z\mid\cF_{k-1})$, martingale
orthogonality gives $\Var Z=\sum_k\E D_k^2$.  Also
$D_k=\E(Z-Z^{(k)}\mid\cF_k)$, so conditional Jensen proves
\eqref{eq:efron-stein-weak}.  The sharper factor-$1/2$ form is the
standard Efron--Stein inequality; see
Boucheron--Lugosi--Massart~\cite[Theorem~3.1]{BLM2013}.

\begin{lemma}[The independent-pair average concentrates]
\label{lem:D-concentration}
For every fixed $1\leq A<\infty$,
\begin{equation}\label{eq:D-variance}
  \Var(D_{n,A})\leq\frac{4A^2}{n}.
\end{equation}
\end{lemma}

\begin{proof}
Replacing one clock $X_k$ changes only summands in
\eqref{eq:D-A-def} with $i=k$ or $j=k$, at most $2n$ terms.  Each term
lies in $[0,A]$, so
$|D_{n,A}-D_{n,A}^{(k)}|\leq2A/n$.  Applying
\eqref{eq:efron-stein-weak} gives
\[
 \Var(D_{n,A})\leq n\left(\frac{2A}{n}\right)^2
 =\frac{4A^2}{n}.
\]
\end{proof}

\begin{proposition}[Truncated switching intensity]
\label{prop:truncated-intensity}
For every fixed $1\leq A<\infty$,
\begin{equation}\label{eq:truncated-L2}
 \sup_{r_-\leq r\leq r_+}
 \E\left|\frac{S_{n,r}^{(A)}}n-\mu_{n,A}\right|^2
 \longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}
Let $I$ be uniform.  Conditional on the clocks,
\[
 \frac{S_{n,r}^{(A)}}n
 =\E\left[
   \1_{\{L_n(I)>r\}}F_A(I,\sigma_n^r(I))
   \ \middle|\ X
 \right].
\]
The $q=1$ case of Corollary~\ref{cor:truncated-swap-decorrelation} gives
\[
  \E\frac{S_{n,r}^{(A)}}n-\E D_{n,A}\longrightarrow0
\]
uniformly in $r$.  For independent uniform roots $I_1,I_2$ and
independent uniform labels $J_1,J_2$, all independent of the clocks,
\begin{align*}
 \E\left(\frac{S_{n,r}^{(A)}}n\right)^2
 &=\E\prod_{\ell=1}^2
   \left[
    \1_{\{L_n(I_\ell)>r\}}
    F_A\bigl(I_\ell,\sigma_n^r(I_\ell)\bigr)
   \right],\\
 \E D_{n,A}^2
 &=\E\prod_{\ell=1}^2F_A(I_\ell,J_\ell).
\end{align*}
Thus the $q=2$ case of the same corollary gives
\[
  \E\left(\frac{S_{n,r}^{(A)}}n\right)^2
  -\E D_{n,A}^2\longrightarrow0
\]
uniformly in $r$.  Since $\E D_{n,A}=\mu_{n,A}$ and
$\Var(D_{n,A})\to0$ by Lemma~\ref{lem:D-concentration}, the first two
moments of $S_{n,r}^{(A)}/n$ converge uniformly to
$\mu_{n,A}$ and $\mu_{n,A}^2$, respectively.  This is
\eqref{eq:truncated-L2}.
\end{proof}

\begin{corollary}[Mixed truncated switching moments]
\label{cor:mixed-truncated-moments}
Fix $q\geq1$ and $1\leq A_1,\dots,A_q<\infty$.  Then
\begin{equation}\label{eq:mixed-truncated-moments}
 \sup_{\mathbf r\in[r_-,r_+]^q}
 \left|
  \E\prod_{\ell=1}^q\frac{S_{n,r_\ell}^{(A_\ell)}}n
  -\prod_{\ell=1}^q\mu_{n,A_\ell}
 \right|
 \longrightarrow0.
\end{equation}
\end{corollary}

\begin{proof}
Conditional on the clocks, independent uniform roots give
\[
 \E\prod_{\ell=1}^q\frac{S_{n,r_\ell}^{(A_\ell)}}n
 =\E\prod_{\ell=1}^q
 \left[
  \1_{\{L_n(I_\ell)>r_\ell\}}
  F_{A_\ell}(I_\ell,\sigma_n^{r_\ell}(I_\ell))
 \right].
\]
Corollary~\ref{cor:truncated-swap-decorrelation} replaces the right side
by
$\E\prod_{\ell=1}^qD_{n,A_\ell}+o(1)$, uniformly in $\mathbf r$.
Each $D_{n,A_\ell}$ is bounded by $A_\ell$, and
Lemma~\ref{lem:D-concentration} gives
$\E|D_{n,A_\ell}-\mu_{n,A_\ell}|=O(n^{-1/2})$.  A telescoping product
estimate proves~\eqref{eq:mixed-truncated-moments}.
\end{proof}

\begin{theorem}[Annealed switching intensity]
\label{thm:intensity-L1}
For every mesoscopic window $[r_-,r_+]$,
\begin{equation}\label{eq:intensity-L1}
 \sup_{r_-\leq r\leq r_+}
 \E\left|\frac{S_{n,r}}n-1\right|
 \longrightarrow0.
\end{equation}
\end{theorem}

\begin{proof}
For $A\geq1$,
\begin{align*}
 \E\left|\frac{S_{n,r}}n-1\right|
 &\leq
 \E\left|\frac{S_{n,r}^{(A)}}n-\mu_{n,A}\right|
 +|1-\mu_{n,A}|\\
 &\qquad+\frac1n\E\bigl(S_{n,r}-S_{n,r}^{(A)}\bigr).
\end{align*}
For fixed $A$, the first term tends to zero uniformly in $r$ by
Proposition~\ref{prop:truncated-intensity}.  The second term is bounded
by~\eqref{eq:muA-one}, and the third by
Lemma~\ref{lem:selected-tail}.  First let $n\to\infty$, then
$A\to\infty$.
\end{proof}

\begin{corollary}[Higher moments of the switching intensity]
\label{cor:intensity-Lp}
For every $1\leq p<\lambda_\kappa$,
\begin{equation}\label{eq:intensity-Lp}
 \sup_{r_-\leq r\leq r_+}
 \E\left|\frac{S_{n,r}}n-1\right|^p
 \longrightarrow0.
\end{equation}
In particular, the convergence is uniform in $L^2$ whenever
$\kappa<2$.
\end{corollary}

\begin{proof}
The case $p=1$ is Theorem~\ref{thm:intensity-L1}.  Fix
$1<p<\lambda_\kappa$ and choose $u$ with
$p<u<\lambda_\kappa$.  If $I$ is uniform and independent of the clocks,
conditional Jensen and Corollary~\ref{cor:selected-moments} give,
uniformly in $n,r$,
\begin{align*}
 \E\left(\frac{S_{n,r}}n\right)^u
 &=\E\left(
   \E\left[
    \1_{\{L_n(I)>r\}}R_{I,\sigma_n^r(I)}
    \ \middle|\ X
   \right]
  \right)^u\\
 &\leq
 \frac1n\E\sum_{i:L_n(i)>r}R_{i,\sigma_n^r(i)}^u
 \leq C_{\kappa,u}.
\end{align*}
Thus $S_{n,r}/n-1$ is uniformly bounded in $L^u$.  Interpolation between
$L^1$ and $L^u$, together with Theorem~\ref{thm:intensity-L1}, proves
\eqref{eq:intensity-Lp}.
\end{proof}

\begin{corollary}[Mixed untruncated switching moments below the threshold]
\label{cor:mixed-untruncated-moments}
If the fixed integer $q$ satisfies $q<\lambda_\kappa$, then
\begin{equation}\label{eq:mixed-untruncated-moments}
 \sup_{\mathbf r\in[r_-,r_+]^q}
 \left|
  \E\prod_{\ell=1}^q\frac{S_{n,r_\ell}}n-1
 \right|
 \longrightarrow0.
\end{equation}
\end{corollary}

\begin{proof}
Put $Y_{n,r}=S_{n,r}/n$.  Corollary~\ref{cor:intensity-Lp} gives
$\sup_r\|Y_{n,r}-1\|_q\to0$ and
$\sup_{n,r}\|Y_{n,r}\|_q<\infty$.  A telescoping product identity and
H\"older's inequality yield, uniformly in $\mathbf r$,
\[
 \E\left|\prod_{\ell=1}^qY_{n,r_\ell}-1\right|
 \leq\sum_{\ell=1}^q
 \|Y_{n,r_\ell}-1\|_q
 \prod_{k<\ell}\|Y_{n,r_k}\|_q,
\]
which tends to zero.
\end{proof}

\begin{proposition}[Bounded weighted switching intensity]
\label{prop:weighted-switching}
Let $a^{(n)}=(a_{n,ij})_{i,j\in[n]}$ be deterministic real- or
complex-valued arrays with
$\sup_n\max_{i,j}|a_{n,ij}|<\infty$.  Then
\begin{equation}\label{eq:weighted-switching}
 \sup_{r_-\leq r\leq r_+}
 \left|
  \frac1n\E\sum_{i:L_n(i)>r}
   R_{i,\sigma_n^r(i)}a_{n,i,\sigma_n^r(i)}
  -\frac1{n^2}\sum_{i,j=1}^na_{n,ij}
 \right|
 \longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}
Let $B=\sup_n\max_{i,j}|a_{n,ij}|$.  For fixed $A\geq1$, apply
Corollary~\ref{cor:bounded-exact-observables} with $q=1$ and
\[
 \psi_{n,1}(i,j,z)=a_{n,ij}(e^z\wedge A).
\]
This gives, uniformly in $r$,
\begin{align*}
 &\frac1n\E\sum_{i:L_n(i)>r}
  a_{n,i,\sigma_n^r(i)}F_A(i,\sigma_n^r(i))\\
 &\qquad-\E\bigl[a_{n,I,J}F_A(I,J)\bigr]\longrightarrow0.
\end{align*}
For $\kappa>1$, the discarded actual tail is at most
$BC_\kappa A^{-1/(\kappa-1)}$ by Lemma~\ref{lem:selected-tail}, while
the discarded fresh-pair tail satisfies the same bound by
\eqref{eq:independent-R-tail}.  For $\kappa=1$ both tails vanish.
Finally,
\[
 \E[a_{n,I,J}R_{I,J}]
 =\frac1{n^2}\sum_{i,j=1}^na_{n,ij}
\]
by~\eqref{eq:ERij-one}.  Let first $n\to\infty$ and then
$A\to\infty$.
\end{proof}

\begin{corollary}[Marked mesoscopic-cycle first moments]
\label{cor:marked-cycle-moments}
Let $b^{(n)}=(b_{n,j})_{j\in[n]}$ be deterministic real- or
complex-valued marks with $\sup_n\max_j|b_{n,j}|<\infty$, and define
\begin{equation}\label{eq:marked-cycle-count}
 C_{n,r}[b]
 :=\sum_{\substack{C\in\Cyc(\sigma_n)\\|C|=r}}
   \frac1r\sum_{j\in C}b_{n,j}.
\end{equation}
Then
\begin{equation}\label{eq:marked-cycle-first-moment}
 \sup_{r_-\leq r\leq r_+}
 \left|
  r\E C_{n,r}[b]-\frac1n\sum_{j=1}^nb_{n,j}
 \right|
 \longrightarrow0.
\end{equation}
\end{corollary}

\begin{proof}
Apply the marked identity~\eqref{eq:marked-master-switch}, by linearity,
with $\Psi(i,j,\sigma)=b_{n,j}$.  Since every $r$-cycle has $n-r$
labels outside it,
\[
 r(n-r)\E C_{n,r}[b]
 =\E\sum_{i:L_n(i)>r}
   R_{i,\sigma_n^r(i)}b_{n,\sigma_n^r(i)}.
\]
Use Proposition~\ref{prop:weighted-switching} with
$a_{n,ij}=b_{n,j}$ and $r_+=o(n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
By the exact identity~\eqref{eq:first-switch-exact} and
Theorem~\ref{thm:intensity-L1}, uniformly for $r\in[r_-,r_+]$,
\[
  r\E C_{n,r}
  =\frac{n}{n-r}\frac{\E S_{n,r}}n
  =1+o(1),
\]
because $r_+=o(n)$.
\end{proof}

\section{Exponential tilting and the Poisson point process}
\label{sec:tilting}

Fix $a_n\to\infty$ with $a_n=o(n)$, and let
$f\in C_c^+((0,\infty))$.  Choose $0<u<v<\infty$ with
$\supp f\subset[u,v]$.  Set
\begin{equation}\label{eq:f-n-r}
  f_{n,r}:=f(r/a_n),
  \qquad
  Y_n:=\sum_{r\geq1}f_{n,r}C_{n,r}
      =\langle f,\Xi_n\rangle,
\end{equation}
and
\begin{equation}\label{eq:Laplace-tilt}
  \cL_n(t):=\E e^{-tY_n},
  \qquad
  \frac{\dd\Pp_{n,t}}{\dd\Pp}
  :=\frac{e^{-tY_n}}{\cL_n(t)},
  \qquad 0\leq t\leq1.
\end{equation}
Write $\E_t$ for expectation under $\Pp_{n,t}$.

\begin{lemma}[Uniform lower bound for the tilted partition function]
\label{lem:partition-lower}
There is $c_f>0$ such that
\begin{equation}\label{eq:partition-lower}
  \inf_n\inf_{0\leq t\leq1}\cL_n(t)\geq c_f.
\end{equation}
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:main}(i), uniformly for
$ua_n\leq r\leq va_n$,
$\E C_{n,r}\leq C/r$ for all large $n$.  Hence
\[
  \E Y_n
  \leq \|f\|_\infty
       \sum_{ua_n\leq r\leq va_n}\frac Cr
  \leq C_f.
\]
Jensen's inequality gives
$\cL_n(t)=\E e^{-tY_n}\geq e^{-t\E Y_n}\geq e^{-C_f}$.
Absorb finitely many small $n$ into the constant.
\end{proof}

\begin{proposition}[Tilted one-cycle intensity]
\label{prop:tilted-intensity}
Uniformly for $0\leq t\leq1$ and for integers
$ua_n\leq r\leq va_n$,
\begin{equation}\label{eq:tilted-intensity}
  r\E_t C_{n,r}=e^{-tf_{n,r}}+o(1).
\end{equation}
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:master-switch} with
$\Phi(\sigma)=e^{-tY_n(\sigma)}$.  If $j=\sigma^r(i)$ and
$L=L_n(i)>r$, then right-composition by $(i\,j)$ splits the $L$-cycle
into cycles of lengths $r$ and $L-r$.  Therefore
\begin{equation}\label{eq:Y-split}
  Y_n(\sigma\circ(i\,j))-Y_n(\sigma)
  =f_{n,r}+f_{n,L-r}-f_{n,L}.
\end{equation}
If $L>r+va_n$, then $L>va_n$ and $L-r>va_n$, so the last two terms in
\eqref{eq:Y-split} vanish.  On this event,
\[
  e^{-tY_n(\sigma\circ(i\,j))}
  =e^{-tf_{n,r}}e^{-tY_n(\sigma)}.
\]
Thus
\begin{align}
 &\left|
 r(n-r)\E[C_{n,r}e^{-tY_n}]
 -e^{-tf_{n,r}}\E[e^{-tY_n}S_{n,r}]
 \right|
 \nonumber\\
 &\qquad\leq
 2\E\sum_{\substack{i:r<L_n(i)\leq r+va_n}}
 R_{i,\sigma_n^r(i)}.
 \label{eq:tilt-exception-bound}
\end{align}
The factor $2$ is harmless and comes from bounding both exponential
weights by one.

The right side is $o(n)$ uniformly in $r$.  Indeed, for fixed $A$ it is
at most
\[
  2A n\Pp(L_n(I_n)\leq2va_n)
  +2\E\sum_{i:L_n(i)>r}
     R_{i,\sigma_n^r(i)}\1_{\{R_{i,\sigma_n^r(i)}>A\}}.
\]
The first term is $o(n)$ by Corollary~\ref{cor:root-crude}, since
$a_n=o(n)$.  When $\kappa>1$, the second term divided by $n$ is bounded
by $C_\kappa A^{-1/(\kappa-1)}$ by
Lemma~\ref{lem:selected-tail}; let first $n\to\infty$, then
$A\to\infty$.  When $\kappa=1$, all swap factors equal one and the
second term vanishes for every $A\geq1$.

Furthermore, Theorem~\ref{thm:intensity-L1} gives, uniformly in $t,r$,
\begin{equation}\label{eq:weighted-S}
 \left|
 \frac1n\E[e^{-tY_n}S_{n,r}]-\cL_n(t)
 \right|
 \leq
 \E\left|\frac{S_{n,r}}n-1\right|=o(1).
\end{equation}
Divide~\eqref{eq:tilt-exception-bound} by
$n\cL_n(t)$, use Lemma~\ref{lem:partition-lower}, and note that
$(n-r)/n=1+o(1)$ uniformly on the window.  This proves
\eqref{eq:tilted-intensity}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Since $Y_n$ is a finite sum, $\cL_n$ is differentiable and
\[
  -\frac{\dd}{\dd t}\log\cL_n(t)=\E_tY_n
  =\sum_{r\geq1}f_{n,r}\E_tC_{n,r}.
\]
By Proposition~\ref{prop:tilted-intensity}, uniformly in $t\in[0,1]$,
\begin{align}
 \E_tY_n
 &=\sum_r\frac{f_{n,r}e^{-tf_{n,r}}}{r}+o(1).
 \label{eq:log-derivative}
\end{align}
Indeed the uniform error in $r\E_tC_{n,r}$ is multiplied by
$\sum_{ua_n\leq r\leq va_n}|f_{n,r}|/r=O_f(1)$.
Integrating~\eqref{eq:log-derivative} from $0$ to $1$ yields
\begin{align}
 \log\cL_n(1)
 &=-\sum_r\frac1r\int_0^1f_{n,r}e^{-tf_{n,r}}\dd t+o(1)\\
 &=-\sum_r\frac{1-e^{-f(r/a_n)}}r+o(1).
 \label{eq:Laplace-sum}
\end{align}
The summand is supported on $[ua_n,va_n]$, and the Riemann-sum identity
\[
 \sum_r\frac{1-e^{-f(r/a_n)}}r
 =\frac1{a_n}\sum_r
 \frac{1-e^{-f(r/a_n)}}{r/a_n}
 \longrightarrow
 \int_0^\infty(1-e^{-f(x)})\frac{\dd x}{x}
\]
gives
\begin{equation}\label{eq:Laplace-limit}
 \E e^{-\langle f,\Xi_n\rangle}
 \longrightarrow
 \exp\left\{-\int_0^\infty(1-e^{-f(x)})\frac{\dd x}{x}\right\}.
\end{equation}
For a Poisson random measure with locally finite intensity $\mu$, the
Laplace functional is $\exp\{-\int(1-e^{-f})\,\dd\mu\}$; hence the
right side is the Laplace functional of the Poisson point process with
intensity $\dd x/x$.  On the locally compact Polish space
$(0,\infty)$, convergence of Laplace functionals for all
$f\in C_c^+((0,\infty))$ is equivalent to vague convergence in
distribution of the associated locally finite random measures; see
Daley--Vere-Jones~\cite[Proposition~11.1.VIII]{DVJ2008}.  Therefore
\[
  \Xi_n\Rightarrow\PPP(\dd x/x).
\]
\end{proof}

\begin{corollary}[Independence of separated mesoscopic scales]
\label{cor:separated-scales}
Fix an integer $s\geq1$. Suppose
$a_{n,1}\to\infty$, $a_{n,s}=o(n)$, and
$a_{n,j}/a_{n,j+1}\to0$ for $1\leq j<s$. Under
\eqref{eq:comparable}, the vector of random measures
\[
 \left(\sum_{C\in\Cyc(\sigma_n)}\delta_{|C|/a_{n,j}}\right)_{j=1}^s
\]
converges jointly, in the product vague topology on $(0,\infty)$,
to $s$ independent Poisson point processes, each with intensity $\dd x/x$.
\end{corollary}

\begin{proof}
Choose $f_j\in C_c^+((0,\infty))$ and set
$g_{n,r}=\sum_{j=1}^s f_j(r/a_{n,j})$ and
$Y_n=\sum_r g_{n,r}C_{n,r}$. For all large $n$ the supports in the
length coordinate are disjoint. Their union lies between
$u a_{n,1}$ and $v a_{n,s}$ for fixed $0<u<v<\infty$;
this is a mesoscopic window. Moreover
$\sum_r g_{n,r}/r=O(1)$, since $s$ is fixed. The first-moment theorem
and Jensen's inequality therefore give the same uniform positive lower
bound for $\E e^{-tY_n}$ as in Lemma~\ref{lem:partition-lower}.

For every tested length $r$, a split of a cycle longer than
$r+v a_{n,s}$ changes $Y_n$ by exactly $g_{n,r}$. The exceptional
root probability is at most $C_\kappa a_{n,s}/n=o(1)$.
Selected-factor truncation and Theorem~\ref{thm:intensity-L1}, uniformly
over the enclosing mesoscopic window, repeat the proof of
Proposition~\ref{prop:tilted-intensity} with $g_{n,r}$ in place of
$f_{n,r}$. Its error is summable because the total harmonic mass
of the tested supports is bounded. Consequently
\[
 \log\E e^{-Y_n}
 =-\sum_r\frac{1-e^{-g_{n,r}}}{r}+o(1)
 \longrightarrow
 -\sum_{j=1}^s\int_0^\infty(1-e^{-f_j(x)})\frac{\dd x}{x}.
\]
Disjointness of the length supports justifies the last sum. This is
the joint Laplace functional of the stated independent processes.
The random-measure convergence criterion used above, applied on the
disjoint union of $s$ copies of $(0,\infty)$, proves the conclusion.
\end{proof}

\section{Dependency audit, scope, and extensions}

The proof of Theorem~\ref{thm:main} is self-contained under the
comparability hypothesis~\eqref{eq:comparable}.  The short-root estimate
used in the endpoint and tilting arguments is Corollary~\ref{cor:root-crude},
which follows from the exact master switch and the selected-factor moment
bound.  In particular, no macroscopic cycle-limit theorem is imported.
Every probabilistic and combinatorial estimate specific to the Luce model
has been proved in this document.  We cite Boucheron--Lugosi--Massart only for the sharper
standard form of the variance inequality (the weaker form actually used
was proved here), and Daley--Vere-Jones for the general
Laplace-functional criterion for vague convergence of random measures.

The endpoint theorem is a fixed-$q$ estimate in mean conditional total
variation relative to the coarse sigma-field $\cH$.  It is not a
statement conditional on all exact clocks.  The free-depth audit is as
follows.  The environment and prefix-depletion estimates do not depend on
$m$.  The restriction $m\le r_-/3$ is used only to define nonnegative
frozen-prefix lengths.  The condition $m/(hM)\to0$ preserves residual row
and early-cell margins under at most $qm$ terminal deletions.  The
requirement $m\to\infty$ controls the reset term, while $mh$,
$m\rho$, $m^2/M$, and $m\log n/M$ are exactly the accumulated
adaptive-coupling errors in~\eqref{eq:epsilon-terminal}.  No other step
uses the former square-root-depth choice.  The proof does not give uniformity for $r$ of
order $n$, a residual local law after arbitrary deletions, or unrestricted
growth $q=q_n\to\infty$.  The fresh-pair
observables in Corollary~\ref{cor:truncated-swap-decorrelation} share the
same random clock environment and should not be factorized before the
separate concentration step in Section~\ref{sec:switching-intensity}.
Finally, untruncated products of two or more swap factors are not claimed
for arbitrary $\kappa$; Corollaries~\ref{cor:untruncated-swap-decorrelation}
and~\ref{cor:mixed-untruncated-moments} require the natural moment
condition $q<\lambda_\kappa$.

\begin{remark}[Beyond exponential clocks]
The conditional matching and endpoint mechanism is not intrinsically
exponential.  For independent clocks with positive densities $f_{n,i}$,
conditioning on the ordered unlabeled values in a block gives assignment
weights proportional to
\[
 \prod_i f_{n,i}(s_{\pi(i)}).
\]
The hereditary-flatness argument would follow from a blockwise
cross-ratio condition such as
\[
 \max_{a\leq d}\sup_{i,u}\sup_{x,y\in B_a}
 \left|
  \log\frac{f_{n,i}(x)f_{n,u}(y)}
            {f_{n,i}(y)f_{n,u}(x)}
 \right|\longrightarrow0.
\]
The associated clock-swap Radon--Nikodym factor is
\[
 R_{ij}=
 \frac{f_{n,i}(X_j)f_{n,j}(X_i)}
      {f_{n,i}(X_i)f_{n,j}(X_j)}.
\]
A full extension would also require analogues of the core-tail occupancy,
localized root-cycle escape, common-support, and selected-factor uniform
integrability hypotheses.  We record this only as a roadmap, not as a
theorem of the present paper.
\end{remark}

\begin{remark}[Further endpoint questions]
Two natural strengthenings remain open within the present bookkeeping.
For $q=q_n\to\infty$, all constants and bad-event probabilities must be
tracked simultaneously; in particular one encounters terms of the forms
\[
 \frac{q_n^2r_+}{n},\qquad
 q_nmh,\qquad
 \frac{q_n^2m^2}{M},\qquad
 \frac{q_nm}{hM},\qquad
 q_nm\rho,
\]
as well as $q_n(1-\alpha)^m$.  No growing-$q$ conclusion is asserted
here.  Likewise, joint observations
$\sigma_n^{r_1}(I),\dots,\sigma_n^{r_q}(I)$ along one orbit require a new
connected-path exposure argument and are not a corollary of the
independent-root theorem.  The abstract Doeblin comparison,
Proposition~\ref{prop:endpoint-mixing}, and the marked switching identity
provide reusable inputs for these questions.
\end{remark}


\begin{thebibliography}{99}

\bibitem{BCD2026}
J.~Borga, S.~Chatterjee, and P.~Diaconis,
\emph{Permuton and local limits for the Luce model},
\href{https://arxiv.org/abs/2509.07729v3}{arXiv:2509.07729v3},
29 September 2026; accepted for publication in the
\emph{Annals of Applied Probability}.

\bibitem{CDK2024}
S.~Chatterjee, P.~Diaconis, and G.~B. Kim,
\emph{Enumerative theory for the Tsetlin library},
Journal of Algebra \textbf{655} (2024), 139--162.
\href{https://doi.org/10.1016/j.jalgebra.2023.08.009}
{doi:10.1016/j.jalgebra.2023.08.009}.

\bibitem{BLM2013}
S.~Boucheron, G.~Lugosi, and P.~Massart,
\emph{Concentration Inequalities: A Nonasymptotic Theory of Independence},
Oxford University Press, Oxford, 2013.

\bibitem{DVJ2008}
D.~J. Daley and D.~Vere-Jones,
\emph{An Introduction to the Theory of Point Processes, Volume II:
General Theory and Structure}, 2nd ed., Springer, New York, 2008.


\bibitem{Luce1959}
R.~D. Luce,
\emph{Individual Choice Behavior: A Theoretical Analysis},
Wiley, New York, 1959.

\end{thebibliography}
\end{document}